\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{lmodern}
\usepackage[T1]{fontenc}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{booktabs,array,tabularx}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepgfplotslibrary{colormaps}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage{caption}
\usepackage[section]{placeins}
\usepackage[colorlinks,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\definecolor{plus}{HTML}{1D4ED8}
\definecolor{minus}{HTML}{EA580C}
\definecolor{wall}{HTML}{B91C1C}
\definecolor{soft}{HTML}{F1F5F9}
\definecolor{ok}{HTML}{15803D}
\definecolor{amber}{HTML}{D97706}

\newcommand{\Lean}{\textsf{\color{plus}[Lean]}}
\newcommand{\LeanH}[1]{\textsf{\color{plus}[Lean, assuming #1]}}
\newcommand{\lit}{\textsf{\color{black!70}[lit]}}
\newcommand{\num}{\textsf{\color{minus}[num]}}
\newcommand{\here}{\textsf{\color{ok}[here]}}
\newcommand{\heur}{\textsf{\color{black!50}[heur]}}
\newcommand{\pre}{\textsf{\color{amber}[preprint]}}

\newtheorem{fact}{Fact}
\newsavebox{\takebox}
\newenvironment{takeaway}{\par\smallskip\noindent\begin{lrbox}{\takebox}\begin{minipage}{.97\linewidth}\smallskip\small}%
  {\smallskip\end{minipage}\end{lrbox}\colorbox{soft}{\usebox{\takebox}}\par\smallskip}

\newcommand{\piSix}{78498}

\newcommand{\twinsSix}{8169}
\newcommand{\twinsSeven}{58980}

\newcommand{\edgeZeroMeasured}{-0.0198}
\newcommand{\edgeZeroPredicted}{-0.0197}
\newcommand{\twinCellSix}{8169}
\newcommand{\meanOmega}{3.63}

\newcommand{\pairsTwoSix}{8169}
\newcommand{\pairsTwoPredSix}{8247}
\newcommand{\selMomA}{3}
\newcommand{\selMomB}{15}
\newcommand{\selMomC}{135}

\newcommand{\legendreOne}{22}
\newcommand{\legendreFake}{2}
\newcommand{\winAll}{0.618}
\newcommand{\winPrimes}{0.0021}
\newcommand{\winPtwo}{0.632}
\newcommand{\winTwins}{0.0040}
\newcommand{\sizeTrueHalf}{0.27}
\newcommand{\sizeFakeHalf}{0.019}
\newcommand{\logSix}{13.8}
\newcommand{\meanMinusLoglog}{1.00}
\newcommand{\forkDev}{0.3}
\newcommand{\forkS}{8.6}

\newcommand{\fakeInner}{4}

\title{Where the parity barrier sits\\[4pt]\large A map of what each kind of information can see,\\ drawn around the twin prime conjecture}
\author{Jasper Reichardt\thanks{Prepared with extensive use of AI systems (chiefly Anthropic Claude; outside reviews from Google Gemini and OpenAI systems, and one argument from Gemini) for derivations, code,
numerics, formal proofs and drafting; see \S\ref{sec:how}.}}
\date{Version 3, 29 December 2026 (changes since earlier versions are listed in \S\ref{sec:how})}

\begin{document}
\maketitle

\begin{abstract}
Sieve methods count primes by looking at how a set of integers is distributed among the multiples of each number $d$.
Since Selberg it has been known that this information cannot tell the primes apart from a ``fake'' weighting of the
integers that gives every prime weight zero: the \emph{parity barrier}. This paper is a map of that barrier, drawn for
the twin prime conjecture. It proves nothing about twin primes. It explains the mechanism, with a coordinate system
(the $z$-plane of $\sum z^{\Omega(n)}$) in which the barrier is visible; surveys the results that get past the wall,
sorted by where their bilinear structure comes from; records, for each kind of information, which of the three
ingredients twin primes need it supplies; and collects what would suffice, including the 2026 claims (marked as
unrefereed) and a ladder of intermediate statements at the shift $2$. Two observations, proved on paper and not yet refereed, sharpen the routes:
global cancellation of $\mu(p+2)$, even with sieve data at every level, cannot give twins by sieve reasoning (ours); and
in Bombieri's setting, M\"obius-twisted sieve information forces primes at a fixed level $x^{\alpha}$ (by Murty and
Vatwani's mechanism) but not at $x^{1/(7\log\log x)}$ (ours); an unrefereed follow-up by Kovacich shows that no level $x^{1/u(x)}$, $u\to\infty$, suffices uniformly over such sequences. Exact
statements behind the pictures are proved in Lean, the experiments can be rerun, and the failed ideas are listed with
the reason. The paper ends with the open questions.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents

\section{The question and the wall}\label{sec:wall}

A \emph{twin prime} pair is a pair of primes that differ by $2$: $(3,5)$, $(5,7)$, $(11,13)$, $(17,19)$, \dots{} Up to
one million there are \twinsSix{} such pairs, up to ten million \twinsSeven{}. The \emph{twin prime conjecture} says the
list never ends. It is open.

\begin{takeaway}
\textbf{What is known about twin primes.} Chen (1973) \cite{Chen73}: infinitely many primes $p$ with $p+2$ a product of at most two
primes. Zhang, Maynard, Tao and Polymath (2013--14) \cite{Zhang14,Maynard15,P8b}: infinitely many pairs of primes at distance at most $246$; for every $k\ge50$ (and $k=50$
gives $246$), among any admissible $k$ shifts at least two give primes infinitely often --- but which two is not known. Matomäki--Radziwi\l\l--Tao (2019) \cite{MRT19}: prime pairs
$(p,p+h)$ occur with the predicted frequency for almost all $h$ in long enough ranges. Every one of these stops short of
the fixed gap $2$ \lit.
\end{takeaway}

\paragraph{What this paper is, and its limits.} It is a map; it proves nothing about twin primes. After the mechanism
(\S\ref{sec:wall}--\S\ref{sec:plane}, with a coordinate system in which the barrier becomes visible), it surveys what is
known (\S\ref{sec:cell}), records for each kind of information where it stops (\S\ref{sec:kinds}), collects what would
suffice (\S\ref{sec:suffice}), reports what we tested and why it failed (\S\ref{sec:testedall}), and ends with the open
questions and a checklist (\S\ref{sec:frontier}). We prove some exact statements behind the pictures in the proof
assistant Lean and compute what can be computed. A glossary is in
Appendix~\ref{app:gloss}.

\begin{takeaway}
\textbf{How sure is each statement? Six labels.}\\[2pt]
\Lean{} \emph{Machine-checked proof.} The statement is a theorem in the proof assistant Lean; the computer has verified
every step. Where the Lean theorem takes an unproved hypothesis, the label names it.\\
\lit{} \emph{From the published literature.} Someone else proved it, in a refereed publication or a long-standing
standard reference; we cite where.\\
\pre{} \emph{Claimed in a recent preprint.} Unrefereed (most from 2026, several AI-generated or AI-assisted); stated as
a claim, never used as a theorem.\\
\here{} \emph{Argued here.} Our own argument (here or in the author's companion preprint), not refereed and not
machine-checked.\\
\num{} \emph{Computer experiment.} A finite computation, for example counting up to $10^7$. It shows what happens up to
that size and proves nothing about what happens as $x\to\infty$.\\
\heur{} \emph{Heuristic.} A plausible argument or a reading of the evidence, not a proof.
\end{takeaway}

\paragraph{What a sieve sees.} The best tools for problems like this are \emph{sieves}. A sieve starts from a set of
integers and removes those divisible by $2$, by $3$, by $5$, \dots{}; what survives is, roughly, the primes
(Figure~\ref{fig:sieve}, left). To do this a sieve uses one kind of input: for each modulus $d$, the number $A_d$ of
members of the set that are multiples of $d$. A sieve knows $A_d=(\text{density})\cdot x/d+r_d$ with the errors $r_d$
small \emph{on average over $d\le D$}; the cut-off $D$ is called the \emph{level}. For the primes,
Bombieri--Vinogradov gives level $x^{1/2}$ unconditionally; the Elliott--Halberstam conjecture would give almost $x$
\cite{Bom65,Vin65,EH70} \lit. We call this \emph{sieve information} (in the literature also ``Type~I information'' or ``level of distribution'').
It is powerful: it gives the right order of magnitude for twin primes as an upper bound, Chen's theorem, and, with other
inputs, bounded gaps. It never proves that a set contains a single prime. (Textbook treatments of sieves and of the parity problem:
\cite{FI10,Sel91,Ten15}.)

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=0.56cm,y=0.56cm]
\input{sieve_grid.tex}
\end{tikzpicture}\hspace{0.5cm}
\begin{tikzpicture}
\begin{axis}[width=8.2cm,height=6.2cm,xmode=log,ymode=log,xlabel={modulus $d$},ylabel={$|A_d(\text{fake})-A_d(\text{all})|\,/\,(x/d)$},
  legend style={font=\scriptsize,at={(1.03,0.5)},anchor=west},xmin=1,xmax=1000]
\addplot[plus!40,mark=*,mark size=1.2pt,only marks] table[x=d,y=absrel,restrict expr to domain={\thisrow{x}}{100000:100000}]{typeIrel_table.tex};
\addplot[plus!70,mark=*,mark size=1.2pt,only marks] table[x=d,y=absrel,restrict expr to domain={\thisrow{x}}{1000000:1000000}]{typeIrel_table.tex};
\addplot[plus,mark=*,mark size=1.2pt,only marks] table[x=d,y=absrel,restrict expr to domain={\thisrow{x}}{10000000:10000000}]{typeIrel_table.tex};
\addplot[black!50,dashed,no marks] table[x=d,y=band,restrict expr to domain={\thisrow{x}}{1000000:1000000}]{typeIrel_table.tex};
\legend{$x=10^5$,$x=10^6$,$x=10^7$,square-root size at $10^6$}
\end{axis}
\end{tikzpicture}
\caption{\textbf{What a sieve sees.} Top: the sieve of Eratosthenes up to $100$; removing the multiples of $2,3,5,7$
(blue shades) leaves $1$ and the primes (red; $2,3,5,7$ themselves are red too). Bottom: the relative difference between
how many multiples of $d$ Selberg's fake (Figure~\ref{fig:strip}) has and how many all integers have. The differences are
of square-root size and shrink as $x$ grows \num; that they tend to $0$ is the prime number theorem \lit. A sieve cannot
tell the fake from the integers --- yet the fake contains no primes. Data: \texttt{data/sieve\_grid.tex},
\texttt{data/typeIrel.dat}.}\label{fig:sieve}
\end{figure}

\paragraph{Selberg's fake.} Write $\Omega(n)$ for the number of prime factors of $n$ counted with multiplicity, and
$\lambda(n)=(-1)^{\Omega(n)}$ (the Liouville function). Selberg's weights \cite{Sel49,Sel91} $1+\lambda(n)$ are $2$ on integers with an even
number of prime factors and $0$ on those with an odd number, every prime included (Figure~\ref{fig:strip}).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=\textwidth,height=3.4cm,xmin=0.3,xmax=60.7,ymin=-0.2,ymax=2.2,axis lines=none,clip=false,
  colormap={pm}{color=(minus) color=(plus)}]
\addplot[scatter,only marks,mark=square*,mark size=3.1pt,point meta=\thisrow{lam}] table[x=n,y expr=1.5]{strip_table.tex};
\addplot[only marks,mark=*,mark size=1.1pt,white] table[x=n,y expr=1.5,restrict expr to domain={\thisrow{prime}}{1:1}]{strip_table.tex};
\addplot[ybar,bar width=4.5pt,fill=plus!60,draw=none] table[x=n,y expr=0.35*\thisrow{weight}]{strip_table.tex};
\node[anchor=east,font=\small] at (axis cs:0,1.5) {$\lambda(n)$};
\node[anchor=east,font=\small] at (axis cs:0,0.35) {$1+\lambda(n)$};
\pgfplotsinvokeforeach{1,10,20,30,40,50,60}{\node[font=\scriptsize,anchor=north] at (axis cs:#1,-0.05) {#1};}
\end{axis}
\end{tikzpicture}
\caption{\textbf{Selberg's fake.} Top: $\lambda(n)$ for $n\le60$ (blue $+1$: an even number of prime factors; orange
$-1$: odd; white dots: primes). Bottom: the weights $1+\lambda(n)$. They keep exactly the integers with an even number of
prime factors and give every prime weight $0$. Data: \texttt{data/strip.dat}.}\label{fig:strip}
\end{figure}

\begin{takeaway}
\textbf{Why $\lambda$ cancels on the multiples of every $d$.} $\lambda$ is \emph{completely multiplicative}:
$\lambda(dm)=\lambda(d)\lambda(m)$, because the prime factors of $dm$ are those of $d$ together with those of $m$. So the
multiples of $d$, read through $\lambda$, are the sequence $\lambda(1),\lambda(2),\lambda(3),\dots$ again, with every
sign multiplied by the fixed sign $\lambda(d)$ (Figure~\ref{fig:multiples}):
\[ \sum_{n\le x,\ d\mid n}\lambda(n)=\lambda(d)\sum_{m\le x/d}\lambda(m). \] \Lean
The prime number theorem is equivalent to $\sum_{m\le y}\lambda(m)=o(y)$. So the fake has the same number of multiples
of $d$ as the constant sequence, up to a small error, for every $d$ --- and that is all a sieve looks at.
\end{takeaway}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=9.4cm,height=3.4cm,xmin=0.3,xmax=40.7,ymin=0.4,ymax=3.6,axis lines=none,clip=false,scale only axis=false,
  colormap={pm}{color=(minus) color=(plus)}]
\addplot[scatter,only marks,mark=square*,mark size=2.6pt,point meta=\thisrow{l1}] table[x=m,y expr=3]{strip3_table.tex};
\addplot[scatter,only marks,mark=square*,mark size=2.6pt,point meta=\thisrow{l3}] table[x=m,y expr=2]{strip3_table.tex};
\addplot[scatter,only marks,mark=square*,mark size=2.6pt,point meta=\thisrow{l4}] table[x=m,y expr=1]{strip3_table.tex};
\node[anchor=east,font=\scriptsize] at (axis cs:0,3) {$\lambda(m)$};
\node[anchor=east,font=\scriptsize] at (axis cs:0,2) {$\lambda(3m)$};
\node[anchor=east,font=\scriptsize] at (axis cs:0,1) {$\lambda(4m)$};
\end{axis}
\end{tikzpicture}\hspace{0.3cm}
\begin{tikzpicture}
\begin{axis}[width=5.6cm,height=4.2cm,xlabel={$y$},ylabel={$\frac1y\sum_{m\le y}$},ymin=-0.08,ymax=0.08,scaled x ticks=base 10:-4,
  legend style={font=\tiny,at={(0.97,0.97)},anchor=north east,fill=white}]
\addplot[plus,thick,no marks] table[x=y,y=S1]{cumsums_table.tex};
\addplot[minus,thick,no marks] table[x=y,y=S3]{cumsums_table.tex};
\addplot[ok,thick,no marks,dashed] table[x=y,y=S4]{cumsums_table.tex};
\legend{$\lambda(m)$,$\lambda(3m)$,$\lambda(4m)$}
\end{axis}
\end{tikzpicture}
\caption{\textbf{The multiples of $d$ are $\lambda$ again.} Left: the row $\lambda(3m)$ is the row $\lambda(m)$ with
every colour flipped ($\lambda(3)=-1$); the row $\lambda(4m)$ is identical to it ($\lambda(4)=+1$). Right: their averages
up to $y=10^5$, all hugging zero (the orange curve is the blue one mirrored; the green one coincides with the blue).
Data: \texttt{data/strip3.dat}, \texttt{data/cumsums.dat}.}\label{fig:multiples}
\end{figure}

\paragraph{A worked example.} Sieving the integers up to $100$ by $2,3,5,7$ is inclusion--exclusion,
$S=\sum_{d\mid 210}\mu(d)A_d$, and leaves \legendreOne{} survivors ($1$ and the primes from $11$ to $97$). Do the same
with the weights $1+\lambda$: the survivors are the same numbers, but each prime now has weight $0$ and $1$ has weight
$2$, so $S=\legendreFake$. The two sequences have almost the same $A_d$ for small $d$ (Figure~\ref{fig:sieve}), but
inclusion--exclusion needs $A_d$ for \emph{every} $d\mid210$, including $d=210$, where $A_d$ is $0$ or $1$ and a ``small
relative error'' means nothing. A sieve controls $A_d$ only up to its level $D<x$; there the two sequences agree, and the
survivor counts differ: \legendreOne{} against \legendreFake. Figure~\ref{fig:fork} shows the same fork at scale.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=10.5cm,height=5.6cm,xlabel={$s=\log x/\log y$ (sieving by all primes below $y$)},
  ylabel={survivors, relative to the integers},xmin=1,xmax=10,ymin=-0.1,ymax=2.1,legend style={font=\scriptsize,at={(0.97,0.97)},anchor=north east,fill=white}]
\addplot[minus,thick,mark=*,mark size=1pt] table[x=s,y=minus]{fork_table.tex};
\addplot[plus,thick,mark=*,mark size=1pt] table[x=s,y=plus]{fork_table.tex};
\addplot[black!40,dashed,domain=1:10] {1};
\legend{weights $1-\lambda$,weights $1+\lambda$ (Selberg's fake),all integers}
\end{axis}
\end{tikzpicture}
\caption{\textbf{Where the truth and the fake part ways.} For $x=10^7$: the integers up to $x$ with no prime factor
below $y$, counted with weight $1+\lambda$ and with weight $1-\lambda$, relative to their plain count. Sieving by small
primes only ($s\ge\forkS$), all three agree to within $\forkDev\%$: the fake is invisible. Sieving almost up to $x$ (small $s$),
the survivors are mostly primes, the fake loses them all, and the curves fork to $0$ and $2$. A sieve's information is
reliable on the right; the question lives on the left. \num. Data: \texttt{data/fork.dat}.}\label{fig:fork}
\end{figure}

\paragraph{Twin primes.} For twin primes the analogous weights are $1-\lambda(n)\lambda(n+2)$, which vanish whenever $n$
and $n+2$ are both prime (Polymath8b \cite{P8b}). They fool a sieve \emph{provided} $\lambda(n)\lambda(n+2)$ cancels on the
multiples of every $d$ up to $\sqrt x$ --- binary Chowla's conjecture \emph{in progressions}, a Bombieri--Vinogradov-type
statement for $\lambda(n)\lambda(n+2)$ that is much stronger than Chowla's conjecture itself and is not proved. (The
ordinary two-point Chowla conjecture at a fixed shift is claimed in 2026 manuscripts \cite{OAI007,Lic26} \pre; those
claims give no uniformity in the moduli.) So for twins the barrier is a theorem \emph{under that hypothesis}: a procedure that sees only sieve data and recognised twin pairs at their true
density would, assuming binary Chowla in progressions, refute the quantitative twin prime conjecture
\LeanH{binary Chowla in progressions, sieve level at least $\sqrt x$}. Nobody
expects either hypothesis to fail.

\begin{takeaway}
\textbf{The wall in one sentence.} Sieve information cannot see whether an integer has an even or an odd number of prime
factors, and a prime is exactly an integer with \emph{one} --- an odd number --- of prime factors. More level alone is not enough:
below Elliott--Halberstam's level the ambiguity is a whole function space, and even under EH one unknown parameter
remains \cite{Fo05,FM24,Bom76}.
\end{takeaway}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=12cm,y=1cm,font=\scriptsize]
\draw[thick,-{Stealth}] (0,0) -- (1.05,0) node[right] {level $x^\theta$};
\foreach \t/\l in {0/0,0.5/{\tfrac12},0.6667/{\tfrac23},1/1} {\draw (\t,0.08) -- (\t,-0.08) node[below] {$\l$};}
\draw[plus,very thick] (0,0.35) -- (0.5,0.35) node[midway,above,align=center] {known for the primes\\(Bombieri--Vinogradov; also under GRH)};
\draw[plus!50,very thick,dashed] (0.5,0.35) -- (0.995,0.35) node[midway,above,align=center] {Elliott--Halberstam (conjecture)};
\draw[amber,thick,{Stealth}-] (0.6667,0.95) -- (0.6667,1.5) node[above,align=center] {Friedlander--Iwaniec's asymptotic sieve:\\more than $\tfrac23$ and Type II (Harman: lower bounds from $\tfrac12$)};
\fill[wall!20] (0,-0.75) rectangle (0.995,-1.25);
\node[wall,align=center] at (0.5,-1.0) {parity barrier: a whole function space of fakes (Ford; Ford--Maynard)};
\fill[wall] (1,-1.0) circle (3pt) node[right=3pt,align=left] {one parameter under EH\\(Bombieri)};
\end{tikzpicture}
\caption{\textbf{Level and parity are different axes.} The level of distribution (top) measures how far the sieve data
reach. The parity barrier (bottom) holds at every level; below Elliott--Halberstam's level the set of sequences a sieve cannot distinguish from the primes
is infinite-dimensional, and under EH (level $x^{1-\varepsilon}$) it shrinks to one unknown parameter
\cite{Bom76,TaoB} \lit, \cite{FM24} \pre.
More level is valuable, but it does not by itself break parity.}\label{fig:ruler}
\end{figure}

\section{Why a parity, and not a trinity?}\label{sec:trinity}

If the wall is about ``even or odd'', why not ``remainder mod $3$''? (This section uses the weight $z^{\Omega(n)}$
for a complex number $z$; \S\ref{sec:plane} develops it fully.) Replace $-1$ by a cube root of unity
$\omega=e^{2\pi i/3}$ and build the analogous fake $f_3(n)=1-\cos\big(2\pi(\Omega(n)-1)/3\big)$. It is non-negative,
vanishes on every prime, and averages to $1+o(1)$. Is it invisible to sieves too?

No. By the Selberg--Delange theorem \cite{Sel54,Del59,Del71,Ten15} (the prime number theorem for $\sum z^{\Omega(n)}$, from its Dirichlet series
$\zeta(s)^z\times(\text{harmless})$) the average of $z^{\Omega(n)}$ is governed by $1/\Gamma(z)$, and $1/\Gamma$ vanishes
only at $0,-1,-2,\dots$ \lit. On the unit circle, where all roots of unity live, \emph{the only such point is $-1$}
\Lean. So the sum of $\lambda=(-1)^{\Omega}$ over $n\le x$ cancels beyond every power of $\log x$ (at $z=-1$ every term of the
Selberg--Delange expansion vanishes, which is the prime number theorem for $\lambda$), while the sum of
$\omega^{\Omega(n)}$ is of size $x(\log x)^{-3/2}$. Sieve axioms ask for errors smaller than every power of $\log x$;
the parity fake meets that, the trinity fake does not. Figure~\ref{fig:trinity} shows the difference growing with $x$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=8.6cm,height=5.6cm,xlabel={$D/\sqrt x$},ylabel={$\sum_{d\le D}|r_d|\;/\;\pi(x)$},xmin=0,xmax=1.02,ymin=0,
  legend style={font=\scriptsize,at={(1.03,0.5)},anchor=west},legend cell align=left]
\addplot[minus!40,thick,mark=square*,mark size=1pt] table[x=frac,y=trinity,restrict expr to domain={\thisrow{x}}{100000:100000}]{footratio_table.tex};
\addplot[minus!70,thick,mark=square*,mark size=1pt] table[x=frac,y=trinity,restrict expr to domain={\thisrow{x}}{1000000:1000000}]{footratio_table.tex};
\addplot[minus,thick,mark=square*,mark size=1pt] table[x=frac,y=trinity,restrict expr to domain={\thisrow{x}}{10000000:10000000}]{footratio_table.tex};
\addplot[plus!40,thick,mark=*,mark size=1pt] table[x=frac,y=parity,restrict expr to domain={\thisrow{x}}{100000:100000}]{footratio_table.tex};
\addplot[plus!70,thick,mark=*,mark size=1pt] table[x=frac,y=parity,restrict expr to domain={\thisrow{x}}{1000000:1000000}]{footratio_table.tex};
\addplot[plus,thick,mark=*,mark size=1pt] table[x=frac,y=parity,restrict expr to domain={\thisrow{x}}{10000000:10000000}]{footratio_table.tex};
\legend{trinity $10^5$,trinity $10^6$,trinity $10^7$,parity $10^5$,parity $10^6$,parity $10^7$}
\end{axis}
\end{tikzpicture}
\caption{\textbf{Footprints in the sieve data, as $x$ grows.} The total sieve error $\sum_{d\le D}|r_d|$ of each fake,
relative to the number of primes it hides, for moduli up to $\sqrt x$. The parity fake's footprint \emph{falls} as $x$
grows (light to dark blue), though at $x=10^7$ it is still about a third of $\pi(x)$; the trinity fake's
\emph{rises}. Only the trend separates them. A finite computation cannot prove the trend; the asymptotic
statement is the $1/\Gamma$ fact above. \num. Data: \texttt{data/footratio.dat}.}\label{fig:trinity}
\end{figure}

Why does $1/\Gamma$ decide this? Near $s=1$ the Dirichlet series of $z^{\Omega(n)}$ behaves like $(s-1)^{-z}$. For
$z\in\{0,-1,-2,\dots\}$ this is analytic at $s=1$, there is no singularity to produce a main term, and the Hankel integral
that gives the factor $1/\Gamma(z)$ vanishes. Note also that a single modulus does not betray the trinity fake (its error
$x(\log x)^{-3/2}$ is already $o(\pi(x))$); it is the sum over all moduli $d\le D$, inflated by $\sum_{d\le D}1/d\asymp\log x$,
that exceeds what a sieve tolerates.

\begin{takeaway}
\textbf{Among fakes built from $\Omega$ mod $k$, only those built from $\lambda$ are invisible to sieve data}, because $-1$
is the only root of unity at which $1/\Gamma$ vanishes \Lean{} (the $\Gamma$ fact) \here{} (the reduction). This is a
statement about \emph{multiplicative} fakes. It is not the whole story: below the Elliott--Halberstam level there are also
non-multiplicative fakes, built from the sizes of prime factors, forming an infinite-dimensional family
\cite{FM24}; the structural source of the parity, visible in Bombieri's asymptotic sieve, is the alternating sign with
which Möbius inversion and Buchstab's identity link $\Omega(n)=k$ to $\Omega(n)=k-1$ \cite{Bom76,FI10}.
\end{takeaway}

\section{A coordinate system: the $z$-plane}\label{sec:plane}

The idea that started this project was to keep all of $\Omega(n)$, not only its parity. A clean way to do that is a
generating function. For a complex number $z$ put
\[
  \mathrm{gen}_x(z)=\sum_{n\le x} z^{\Omega(n)}, \qquad G_x(z,w)=\sum_{n\le x} z^{\Omega(n)}\,w^{\Omega(n+2)} .
\]
The coefficient of $z^1$ in $\mathrm{gen}_x$ counts primes; the coefficient of $z^1w^1$ in $G_x$ counts twin pairs
\Lean. At $z=-1$ we get back $\lambda$: $\mathrm{gen}_x(-1)=\sum_{n\le x}\lambda(n)$. So $z$ is a dial: at $z=1$ it
counts everything, at $z=-1$ it measures parity, near $z=0$ it isolates integers with few prime factors.

\paragraph{The fake is a rotation.} In these coordinates Selberg's fake is
$\sum_{n\le x}(1+\lambda(n))z^{\Omega(n)}=\mathrm{gen}_x(z)+\mathrm{gen}_x(-z)$, an \emph{even} function of $z$ \Lean.
The ambiguity a sieve cannot resolve is $z\mapsto -z$, a rotation by $180^\circ$. (A mirror would be $z\mapsto\bar z$; the
two agree only on the imaginary axis, and that line is the boundary of what follows.) For pairs the fake is
$G(z,w)-G(-z,-w)$, odd under the double rotation \Lean.

\paragraph{Where the fake hides.} By Selberg--Delange \cite{Ten15} \lit, for $|z|\le R$ with any fixed $R<2$,
$\mathrm{gen}_x(z)\approx \frac{H(z)}{\Gamma(z)}\,x(\log x)^{z-1}$, where $H$ is a harmless Euler product. The size is
governed by $(\log x)^{\operatorname{Re}z}$. Concretely, at $x=10^6$ ($\log x\approx\logSix$) and $z=\tfrac12$ the true
term is about $\sizeTrueHalf\,x$ and the fake term (at $z=-\tfrac12$) about $\sizeFakeHalf\,x$, ignoring the $\Gamma$ and
$H$ factors. So on the right half-plane the fake is negligible, on the left it dominates, and on the imaginary axis the
two have the same size (Figure~\ref{fig:plane}).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=8.6cm,height=8.6cm,view={0}{90},axis equal image,xmin=-1.9,xmax=1.9,ymin=-1.9,ymax=1.9,
  xlabel={$\operatorname{Re} z$},ylabel={$\operatorname{Im} z$},colorbar,colorbar style={ylabel={$\log_{10}\bigl(|\mathrm{gen}(-z)|/|\mathrm{gen}(z)|\bigr)$},ylabel style={font=\scriptsize}},
  colormap={div}{color=(plus) color=(white) color=(minus)},point meta min=-3,point meta max=3,unbounded coords=jump]
\addplot3[surf,shader=flat corner,mesh/ordering=y varies] table[x=x,y=y,z=c,meta=c]{ratio_table.tex};
\draw[very thick,black] (axis cs:0,-1.85) -- (axis cs:0,1.85);
\node[font=\scriptsize,fill=white,inner sep=1pt] at (axis cs:1.05,1.35) {fake negligible};
\node[font=\scriptsize,fill=white,inner sep=1pt] at (axis cs:-1.05,1.35) {fake dominates};
\fill (axis cs:0.9,0.5) circle (1.6pt) node[right,font=\scriptsize] {$z$};
\fill (axis cs:-0.9,-0.5) circle (1.6pt) node[left,font=\scriptsize] {$-z$};
\draw[-{Stealth[length=4pt]},thick] (axis cs:0.9,0.5) arc[start angle=29,end angle=209,radius=1.03];
\end{axis}
\end{tikzpicture}
\caption{\textbf{The parity half-plane.} Colour: how much larger the fake term $\mathrm{gen}(-z)$ is than the true term
$\mathrm{gen}(z)$, $x=10^6$, $\log_{10}$ scale. Blue: the fake is negligible; orange: it dominates. On the imaginary
axis (black) the two are exactly equal in size \Lean. The arrow is the rotation $z\mapsto-z$ a sieve cannot detect.
The darker spots are zeros of $\mathrm{gen}(z)$ or $\mathrm{gen}(-z)$ (\S\ref{sec:zeros}); the disc is cut at
$|z|=1.85$ because Selberg--Delange needs $|z|<2$. The prime count is the slope at the origin, on the boundary. Data:
\texttt{data/ratio.dat}.}\label{fig:plane}
\end{figure}

\begin{fact}[The parity half-plane]\label{fact:P1}
(a) On the imaginary axis the true term and the fake have the same size: $|\mathrm{gen}_x(iy)|=|\mathrm{gen}_x(-iy)|$ for
every $x$ and $y$ \Lean. (b) On any compact set of the open right half-plane inside $|z|<2$,
$\mathrm{gen}_x(-z)/\mathrm{gen}_x(z)\to0$; on any compact set of the open left half-plane inside $|z|<2$ the
ratio tends to $\infty$, in the form $|\mathrm{gen}_x(z)|\le\varepsilon|\mathrm{gen}_x(-z)|$ eventually, which stays
meaningful at the zeros of $\mathrm{gen}_x$ near $z=-1$ \LeanH{the Selberg--Delange asymptotic}. (c) The prime count is $\mathrm{gen}_x'(0)$, the slope at the origin. The fake is even, so its slope at $0$
is zero whatever the primes do \Lean.\\
\emph{Reading} \heur: a method that cannot distinguish $z$ from $-z$ sees $\mathrm{gen}_x$ where the fake is negligible
and loses it where the fake dominates; the prime count sits on the boundary and is odd under $z\mapsto-z$, exactly the
part such a method cannot see. The content is classical (Selberg; Bombieri's asymptotic sieve \cite{Sel91,Bom76,Fo05}); the half-plane packaging
was not found in the sources we opened.
\end{fact}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}
\begin{axis}[name=A,width=6.4cm,height=6.4cm,view={0}{90},axis equal image,xmin=-0.5,xmax=7.5,ymin=-0.5,ymax=7.5,
  xlabel={$\Omega(n)$},ylabel={$\Omega(n+2)$},title={\small all $n\le 10^6$},colormap/viridis,point meta min=0,point meta max=5.5,
  unbounded coords=jump,xtick={0,...,7},ytick={0,...,7}]
\addplot[matrix plot*,mesh/cols=8,point meta=explicit] table[x=a,y=b,meta=c]{joint_table.tex};
\draw[wall,very thick] (axis cs:0.5,0.5) rectangle (axis cs:1.5,1.5);
\node[font=\tiny,white] at (axis cs:1,1) {\twinCellSix};
\end{axis}
\begin{axis}[at={(A.east)},anchor=west,xshift=1.1cm,width=6.4cm,height=6.4cm,view={0}{90},axis equal image,xmin=-0.5,xmax=7.5,ymin=-0.5,ymax=7.5,
  xlabel={$\Omega(n)$},title={\small weights $1-\lambda(n)\lambda(n+2)$},colormap/viridis,point meta min=0,point meta max=5.5,
  unbounded coords=jump,xtick={0,...,7},ytick={0,...,7},colorbar,colorbar style={ylabel={$\log_{10}$ count (white: weight $0$)},ylabel style={font=\scriptsize}}]
\addplot[matrix plot*,mesh/cols=8,point meta=explicit] table[x=a,y=b,meta=c]{fake_table.tex};
\draw[wall,very thick] (axis cs:0.5,0.5) rectangle (axis cs:1.5,1.5);
\end{axis}
\end{tikzpicture}
\caption{\textbf{The checkerboard.} Left: how often $(\Omega(n),\Omega(n+2))=(a,b)$ for $n\le10^6$. The red square is
$(1,1)$: the \twinCellSix{} twin pairs. (The cell $(0,1)$ is the single $n=1$.) Right: the same table under the gap-2
fake, which doubles the cells with $a+b$ odd and erases those with $a+b$ even: a checkerboard, with the twin cell on a
white square. If binary Chowla holds in progressions, sieve information cannot tell the two tables apart. Data:
\texttt{data/joint.dat}, \texttt{data/fake.dat}.}\label{fig:checker}
\end{figure}

\paragraph{The checkerboard.} For twin primes the picture is a table (Figure~\ref{fig:checker}). The fake erases every
cell with $a+b$ even, including the twin cell, and doubles the rest. In the $z$-plane, twin primes sit at the origin of
the line $w=-z$: the coefficient of $z^2$ in $G(z,-z)$ is exactly minus the twin count \Lean.

\section{What is known: the ways through the wall, and the empty cell}\label{sec:cell}

The parity barrier has been broken, many times, for other problems. We collected 43 such results (the catalogue is in the accompanying repository). They take their bilinear information from five places: an Euler product;
the arithmetic of a number ring (Friedlander--Iwaniec, primes $x^2+y^4$, using the Gaussian integers \cite{FI98a}; Heath-Brown,
$x^3+2y^3$ \cite{HB01}); the Fourier structure of digit sets (Mauduit--Rivat, Bourgain, Maynard \cite{MR10,Bou15,May19,May19s}); GL(2) spectral theory and
dispersion (Duke--Friedlander--Iwaniec, Merikoski \cite{DFI95,Mer25}); and averaging over a second free variable \cite{MRT19,GT08,GS24} \lit.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=5.6cm,y=2.4cm,font=\scriptsize,every node/.append style={text width=5.0cm}]
\foreach \i/\t in {1/{one free variable},2/{two or more free variables}} {\node[font=\small\bfseries,align=center] at (\i,2.72) {\t};}
\foreach \j/\t in {1/{total degree $1$},2/{total degree $\ge2$}} {\node[font=\small\bfseries,anchor=east,align=right,text width=1.5cm] at (0.5,\j) {\t};}
\foreach \i in {1,2} {\foreach \j in {1,2} {\draw[black!25,fill=soft] (\i-0.48,\j-0.45) rectangle (\i+0.48,\j+0.45);}}
\node[align=center] at (1,1) {primes themselves (PNT), in short intervals; $\lfloor n^c\rfloor$ (Piatetski-Shapiro); restricted digits (Maynard)};
\node[align=center,black!55] at (2,1) {classical (one linear form in several variables)};
\node[align=center,font=\scriptsize] at (2,2) {$x^2+y^4$ (FI); $x^3+2y^3$ (HB); norm forms (Maynard); $X^2+(Y^2+1)^2$ (Merikoski); $a^2+p^4$ (HB--Li); $(p,p+h)$, $h$ averaged (MRT); $n^2+h$, $h$ averaged$^\dagger$; progressions (Green--Tao); $p^2+nq^2$ (Green--Sawhney)};
\draw[wall,very thick,fill=wall!10] (1-0.48,2-0.45) rectangle (1+0.48,2+0.45);
\node[align=center,wall] at (1,2) {\textbf{empty}: twins $n(n+2)$; Goldbach $p(N-p)$; Sophie Germain $n(2n+1)$; $n^2+1$; $n^3+2$\\[3pt]{\color{black!60}\tiny nearest: Chen, Iwaniec ($P_2$); Maynard--Tao; $P^+(n^2+1)>n^{1.3}$}};
\end{tikzpicture}
\caption{\textbf{Where the known results sit.} A problem asks that some integer forms take prime values. Its shape is
the number of free integer variables and the total degree of the product of those forms. In one free variable, no
statement of total degree $\ge2$ is known --- neither twin primes $n(n+2)$, Goldbach $p(N-p)$, Sophie Germain $n(2n+1)$
nor Landau's $n^2+1$ or $n^3+2$. This is the one-variable case of Schinzel's Hypothesis~H, a classical observation
\lit. What the map adds is the sorting of the parity-breaking results in the right-hand column by their source of
bilinear structure (text) \here. Their nearest neighbours in the empty cell fall short: Chen and Iwaniec get at most two prime factors;
Maynard--Tao get two primes among $k$ shifts without saying which; for $n^2+1$, only the largest prime factor is
controlled. Apart from the open hypotheses of \S\ref{sec:routes}, only Siegel zeros \cite{HB83} (an infinite sequence; excluded by
GRH, and claimed excluded unconditionally in 2026 \cite{OAILS,Ban26} \pre) or a different ring (function fields) reach the
cell. $^\dagger$Claimed in an unrefereed 2026 preprint
\cite{GMPP26}. Sources: \cite{PS53,May19,FI98a,HB01,May20,Mer23b,HBL,MRT19,GT08,GS24,Chen73,Maynard15,Pas26,Mer23}. The sorting
is ``not found among the 43 results we collected'', not a theorem.}\label{fig:cell}
\end{figure}

Sorting the results by the shape of the problem (Figure~\ref{fig:cell}) is a classical observation; the finer point is
in the right-hand column. Each of those results uses its second variable to build the bilinear structure that Type~II
estimates need, from one of the five sources above. In the empty cell there is no second variable to use. The 2026
claims of \S\ref{sec:crack} manufacture one, by restricting to integers with a factor from a window, and so reach
statements about $\lambda(p+2)$ but not twins \here. The closest recent work, an unrefereed 2026 preprint on primes of the form $n^2+h$ for almost
all $h$ \cite{GMPP26}, uses the average over $h$ inside its key estimate; a reading of its proof shows that the
method needs at least $X^{1/3}$ values of $h$ and gives nothing at a single $h$ \here.

\subsection{Function fields, and the missing derivative}\label{sec:ff}
Over $\mathbb F_q[T]$, for $q$ a power of an odd prime $p$ with $q>685090\,p^2$ ($q$ fixed, degree growing), the twin
prime conjecture is a theorem, with the Hardy--Littlewood asymptotic (Sawin--Shusterman \cite{SS22}) \lit. Their
twin count is a hyperbola split of $\Lambda(f)\Lambda(f+a)$ \cite[Thm.~6.3]{SS22}: the small divisors use primes in
progressions to level $1/(2-\omega)\approx0.507$ in degree \cite[Cor.~5.3]{SS22}, and the large ones use
$\Lambda(a+gN)\mu(g)$ for each fixed modulus $N$ with a power saving \cite[Cor.~6.1, $n=1$]{SS22}, to level $(1-\omega)/(2-\omega)\approx0.493$ \lit{} (in our reading, $\Lambda(f+a)\mu(f)$ in one progression,
up to the terms with $\gcd(g,N)>1$); here $\omega\approx0.0261$ is
their (6.27), and the two levels add to exactly $1$ because the split point is shared (\texttt{scripts/ss\_levels.py}).
In our reading this is a Murty--Vatwani-type deduction (\S\ref{sec:twisted}), and the twisted estimate is where the
parity is broken, through Pellet's formula \cite{Pel78,Sti97} \heur: the M\"obius function of a polynomial $f$ is a character of its discriminant, which is built from
the derivative $f'$. Since $(f+2)'=f'$, the derivative does not see the shift, and $\mu(f)$, $\mu(f+2)$ become characters
to the \emph{same} modulus. Over the integers no such derivative exists: every additive map $\mathbb Z\to\mathbb Z$
obeying the Leibniz rule is zero \Lean. The two halves of the derivative survive separately, but not together.
\begin{itemize}
\item Buium's $p$-derivation \cite{Bui97} $\delta_p(x)=(x-x^p)/p$ obeys the exact product rule
$\delta_p(mn)=m^p\delta_p(n)+n^p\delta_p(m)+p\,\delta_p(m)\delta_p(n)$, but it is not additive: the defect is minus the carry
polynomial $((a+b)^p-a^p-b^p)/p$ \Lean, and for $p=2$ the shift by $2$ changes $\delta_2$ by $-2n-1$ \Lean.
\item Digit polynomials (below) are additive without carries but break multiplication.
\end{itemize}
So over $\mathbb Z$ a ``derivative'' can respect multiplication or addition exactly, not both; the function-field step
needs both \here. Nor can the factorisation be transported to another setting that has such a derivative: a function on the odd integers with
values in an integral domain that is multiplicative on coprime arguments and turns the shift $n\mapsto n+2$ into adding
a constant is $0$, $1$, or $n\mapsto n$ \Lean.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,scale=0.92,transform shape]
\node[draw,rounded corners,fill=soft,align=center] (n) at (0,0) {$n=1234$};
\node[draw,rounded corners,fill=soft,align=center] (f) at (6.0,0) {$f_n(T)=T^3+2T^2+3T+4$};
\draw[-{Stealth}] (n) -- node[above=2pt,font=\scriptsize] {digits} (f);
\node[draw,rounded corners,fill=soft,align=center] (n2) at (0,-1.4) {$n+2=1236$};
\node[draw,rounded corners,fill=soft,align=center] (f2) at (6.0,-1.4) {$f_{n+2}=f_n+2$};
\draw[-{Stealth}] (n2) -- node[above,font=\scriptsize] {no carry} (f2);
\node[align=left,ok,font=\scriptsize] at (11.0,-1.4) {$f'_{n+2}=f'_n$: the shift-\\invariant derivative \Lean};
\node[draw,rounded corners,fill=soft] (m) at (0,-2.9) {$17\times18=306$};
\node[draw,rounded corners,fill=soft] (g) at (6.0,-2.9) {$(T+7)(T+8)=T^2+15T+56$};
\draw[-{Stealth}] (m) -- (g);
\node[align=left,wall,font=\scriptsize] at (11.0,-2.9) {$56=5\cdot10+6$, carry $5$;\\$15+5=20$, carry $2$: $306$};
\end{tikzpicture}
\caption{\textbf{Integers as polynomials with carries.} Reading the base-$10$ digits of $n$ as coefficients gives
$f_n$ with $f_n(10)=n$. Adding $2$ without a carry adds $2$ to the polynomial, so its derivative --- the ingredient of the
function-field proof --- is unchanged \Lean. Multiplication is where it breaks: $f_mf_n$ and $f_{mn}$ differ by a
multiple of $T-10$ \Lean{} (its coefficients are the carries, as the example shows). The ``digital Möbius function'' (Möbius of $f_n$ reduced
mod a small prime $\ell$, computed by Pellet without factoring) shows no measurable correlation with $\lambda(n)$, and in our test no
correlation between the values at $m$, $n$ and $mn$ \num.}\label{fig:digits}
\end{figure}

There is one place where the integers do carry such a derivative: their digits (Figure~\ref{fig:digits}). What fails
there is multiplication, because of carries. Carries in addition are well studied (e.g.\ \cite{DF09}); we found no treatment
in the literature of carries in multiplication and factorisation, and in our experiments no multiplicative
information survived them \num. In this language the integers
are ``a polynomial ring with carries''.

\section{Kinds of information, and where each one stops}\label{sec:kinds}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=2.25cm,y=0.66cm,font=\small,scale=0.9,transform shape]
\foreach \c/\t in {1/{the edge\\(few factors)},2/{the sign\\(parity of $\Omega$)},3/{one fixed\\shift $h=2$}} {
  \node[align=center,font=\scriptsize\bfseries,text width=1.9cm] at (\c+1.55,1.0) {\t};}
\foreach \r/\m/\a/\b/\cc in {
  1/{sieve information}/1/0/1,
  2/{one variable (Euler products, RH)}/1/1/0,
  3/{averages over the shift}/1/1/0,
  4/{bulk sign methods (log-averaged)}/0/1/1,
  5/{Gowers norms, inverse theorems}/1/1/0,
  6/{dispersion (divisor-type weights)}/1/0/1,
  7/{Type II for $p+2$ (+ level $\ge x^{1/2}$)}/2/2/2,
  8/{function fields $\mathbb F_q[T]$}/1/1/1,
  9/{a Siegel zero}/2/2/2,
  10/{M\"obius-twisted sieve data}/2/2/2} {
  \node[anchor=east,align=right] at (2.05,-\r) {\m};
  \foreach \v [count=\c] in {\a,\b,\cc} {
    \ifnum\v=1 \fill[ok!55] (\c+1.1,-\r-0.42) rectangle (\c+2.0,-\r+0.42); \node at (\c+1.55,-\r) {\checkmark};\fi
    \ifnum\v=0 \fill[wall!25] (\c+1.1,-\r-0.42) rectangle (\c+2.0,-\r+0.42); \node at (\c+1.55,-\r) {$\times$};\fi
    \ifnum\v=2 \fill[amber!35] (\c+1.1,-\r-0.42) rectangle (\c+2.0,-\r+0.42); \node at (\c+1.55,-\r) {?};\fi}}
\node[anchor=west,font=\scriptsize,align=left] at (5.1,-6.9) {would suffice; level $\tfrac12$ is\\Bombieri--Vinogradov, Type II unknown};
\node[anchor=west,font=\scriptsize,align=left] at (5.1,-8.05) {holds there; no known\\integer analogue};
\node[anchor=west,font=\scriptsize,align=left] at (5.1,-9.15) {would suffice; excluded by GRH,\\claimed excluded (2026) \pre};
\node[anchor=west,font=\scriptsize,align=left] at (5.1,-10.15) {would suffice when ordinary +\\twisted level exceed $1$ (\S\ref{sec:twisted})};
\end{tikzpicture}
\caption{\textbf{The requirement matrix.} Twin primes need all three columns at once: information about integers with
few prime factors (the \emph{edge}), about the parity of their number (the \emph{sign}), at one \emph{fixed} shift.
Green \checkmark: this kind of information handles the requirement (known results); red $\times$: it does not;
amber ?: hypothetical (would hold if the row's hypothesis were true). The dispersion row refers to fixed-shift results
against divisor-type weights (Titchmarsh's divisor problem, Bombieri--Friedlander--Iwaniec \cite{BFI86}); it does not see the sign of
$\lambda$ at the edge.}\label{fig:matrix}
\end{figure}

Figure~\ref{fig:matrix} is the map in one table. Each row is a kind of information; the three columns are what twin
primes need.

\subsection{One variable at a time}
Everything about $n$ alone is in good shape: the prime number theorem, primes in progressions, and under the Riemann
hypothesis error terms of size $x^{1/2+\varepsilon}$. Selberg--Delange \emph{does} break parity in one variable, because
the zero-free region of $\zeta$ is analytic, not sieve, information \lit. What fails for pairs is the \emph{Euler
product}: $n\mapsto z^{\Omega(n)}w^{\Omega(n+2)}$ is not multiplicative, so nothing like $\zeta(s)^z$ exists. Even under RH
and GRH nothing changes at the wall: the known equivalences between zeros of $\zeta$ and primes (Montgomery;
Goldston--Montgomery, under RH) relate zeros to \emph{averaged} pair statistics \cite{Mon73,GM87,Gol04}, and none reaches a fixed gap.

\subsection{Averages over the shift: seeing the landscape, not the bar}
Prime pairs $(p,p+h)$ have the predicted frequency for almost all $h\le H$ once $H\ge x^{8/33+\varepsilon}$
(Matomäki--Radziwi\l\l--Tao \cite{MRT19}) \lit. For the analogous Goldbach problem, under GRH, windows of length
$(\log N)^{6+\varepsilon}$ suffice, with $O(H^{1/2}(\log N)^3)$ exceptions in a window of length $H$
(Kaczorowski--Perelli--Pintz \cite{KPP93}) \lit. The parity-sensitive version exists
as well: $\Lambda(n)\mu(n+h)$, the quantity in Murty--Vatwani's hypothesis, cancels for almost all $h\le H$ once
$H\ge(\log x)^{1+\varepsilon}$ (Lichtman--Teräväinen \cite{LT22}) \lit. Behind the unconditional results of this
kind stand the Matomäki--Radziwi\l\l{} theorem on multiplicative functions in short intervals and its averaged Chowla corollary
\cite{MR16,MRT15} \lit. Figure~\ref{fig:bars} shows what that means: these methods see the landscape of bars, not a
single bar.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=\textwidth,height=5.2cm,xmin=0,xmax=122,ymin=0,area legend,xlabel={shift $h$},ylabel={primes $p\le10^6$ with $p+h$ prime},
  legend style={font=\scriptsize,at={(0.5,1.03)},anchor=south,legend columns=3}]
\addplot[ybar,bar width=3pt,bar shift=0pt,fill=plus!55,draw=none] table[x=h,y=count]{pairs_table.tex};
\addplot[only marks,mark=-,mark size=3pt,thick,black,legend image code/.code={\draw[black,thick] (0cm,0cm) -- (0.3cm,0cm);}] table[x=h,y=predicted]{pairs_table.tex};
\addplot[ybar,bar width=3pt,bar shift=0pt,fill=wall,draw=none] coordinates {(2,\pairsTwoSix)};
\legend{counted,Hardy--Littlewood prediction,the twin bar $h=2$}
\end{axis}
\end{tikzpicture}
\caption{\textbf{One bar.} Prime pairs $(p,p+h)$, $p\le10^6$, for even $h\le120$, and the Hardy--Littlewood prediction \cite{HL23}
(black ticks; the jumps come from divisibility by $3,5,7,\dots$, the ``singular series''). Averaging methods prove that
\emph{almost all} bars have the predicted height. The conjecture is about \emph{one} bar (red: \pairsTwoSix{} counted,
\pairsTwoPredSix{} predicted). An illustration, not evidence \num. Data: \texttt{data/pairs.dat}.}\label{fig:bars}
\end{figure}

Three things stop averaging methods at $h=2$:
\begin{enumerate}
\item \emph{The floor.} Below windows of length about $\log x$ the averaging arguments fail even under GRH (the $h=0$
term dominates; Matomäki--Radziwi\l\l--Tao \cite{MRT19}) \lit.
\item \emph{The collapse.} Going from ``almost all $h$'' to ``$h=2$'' needs an exceptional set smaller than one element;
known methods leave about $\sqrt H$ exceptions (for the Goldbach analogue under GRH, \cite{KPP93}) \lit.
\item \emph{Invisibility.} Gowers-norm methods count patterns given by systems of linear forms of \emph{finite
complexity} (Green--Tao); the pair $(n,n+2)$ in one variable has infinite complexity, which is why these methods cannot
reach it. Quantitatively: changing the correlation at the single shift $h=2$ from its predicted size to zero changes the
$U^2$ norm by a relative amount $O(1/x)$ \here.
\end{enumerate}
The one exact link between different shifts we found that respects $\Omega$ is dilation: multiplying $n$ and $n+2$ by a
prime $p$ turns shift $2$ into shift $2p$, at a cost of the factor $zw$ \here. On the unit circle $|z|=|w|=1$ that costs
nothing --- consistent with Tao's logarithmically averaged two-point Chowla theorem \cite{Tao16} --- and at the twin
corner $z,w\to0$ it costs everything \heur.

\subsection{The edge and the bulk}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=6.2cm,height=5.2cm,ybar,bar width=6pt,xlabel={$\Omega(n)$},ylabel={count},title={\small $n\le10^6$},xmin=0.3,xmax=10.7,ymin=0,
  xtick={1,...,10},scaled y ticks=base 10:-5]
\addplot[fill=plus!45,draw=none,bar shift=0pt] table[x=k,y=count]{omega_hist_table.tex};
\addplot[fill=wall,draw=none,bar shift=0pt] coordinates {(1,\piSix)};
\node[font=\scriptsize,anchor=south west,wall] at (axis cs:0.55,2.35e5) {primes};
\draw[wall,-{Stealth[length=3pt]}] (axis cs:0.95,2.35e5) -- (axis cs:1,0.85e5);
\end{axis}
\end{tikzpicture}\hspace{0.1cm}
\begin{tikzpicture}
\begin{axis}[width=4.6cm,height=5.2cm,xbar,bar width=9pt,xmin=0,xmax=0.85,xtick={0,0.4,0.8},ytick={1,2,3,4},
  yticklabels={all $n$,primes $p$,$p+2$ ($p$ prime),$p+2$ (twins)},xlabel={\shortstack{fraction with a prime\\factor in $[10,1000]$}},
  nodes near coords,nodes near coords style={font=\tiny},y dir=reverse,ymin=0.4,ymax=4.6,enlarge y limits=false]
\addplot[fill=plus!55,draw=none] coordinates {(\winAll,1) (\winPrimes,2) (\winPtwo,3) (\winTwins,4)};
\end{axis}
\end{tikzpicture}
\caption{\textbf{Edge and bulk.} Left: how many integers up to $10^6$ have $k$ prime factors (the average is
$\meanOmega$, about $\log\log x+\meanMinusLoglog$). Primes are the edge, $k=1$. Right: what the strongest sign methods
actually need is a prime factor in a prescribed range. Most integers have one (``the bulk''); primes and the $p+2$ of a
twin pair essentially never do. Every twin prime lies in these methods' exceptional set. \num. Data:
\texttt{data/omega\_hist.dat}, \texttt{scripts/make\_figures.py}.}\label{fig:edge}
\end{figure}

The most powerful recent methods (entropy decrement, divisibility graphs: Tao, Helfgott--Radziwi\l\l, Pilatte \cite{Tao16,HR,Pil}) see the
sign of $\lambda$ at a fixed shift --- but only on integers that have prime factors in prescribed ranges, the
\emph{bulk}. The integers without such factors form an exceptional set, and every twin prime is in it (Figure~\ref{fig:edge}). Sieves are the mirror image: they reach the edge but not the sign.

\subsection{A precision budget}\label{sec:budget}
How good must an estimate be? Three steps, then the catch \heur:
\begin{enumerate}
\item On the line $w=-z$, $G(z,-z)=\sum_n z^{\Omega(n)}(-z)^{\Omega(n+2)}$. Its $z^2$ coefficient is minus the twin
count (the cell $(1,1)$ of Figure~\ref{fig:checker}).
\item On the circle $|z|=r$, that coefficient contributes about $r^2x(\log x)^{-2}$. If you knew $G(z,-z)$ on the circle
with an error smaller than that, you could read the twin count off.
\item Bounding every term by its absolute value (the ``trivial bound'') gives about $r^2x(\log x)^{2r-2}$ (the factor
$r^2$ comes from $1/\Gamma(r)^2$). So a method must beat the trivial bound by the factor $(\log x)^{-2r}$.
\end{enumerate}
The catch: at $r\asymp1/\log\log x$ that factor is of order $1$, so no saving in \emph{size} is needed there --- but then
evaluating $G(z,-z)$ on the circle is itself equivalent to counting integers with $O(1)$ prime factors, the edge, where the
parity-even and parity-odd parts are of comparable size. The budget is therefore a trade-off: far from the origin one
needs a large saving, close to it one needs edge information with the correct sign. Sieves supply neither; entropy
methods save a small power of $\log x$, but only for logarithmically averaged sums and only on the unit circle
(ordinary averages at a fixed shift are claimed in 2026 \cite{OAI007,Lic26} \pre).

\section{What would suffice}\label{sec:suffice}

Some information is known to break parity, and some hypotheses are known to imply twin primes. This section collects
them: bilinear (Type~II) information, M\"obius-twisted sieve information, the conditional routes, and the ladder of
intermediate statements at the shift~$2$.

\subsection{Bilinear (Type II) information}\label{sec:typeII}
What would suffice is known precisely. Friedlander and Iwaniec's asymptotic sieve finds primes in a sequence $(a_k)$ if
two things hold: sieve information to a level beyond $x^{2/3}$, and one \emph{bilinear} (``Type~II'') estimate, their
condition (B) \cite{FI98} \lit. Roughly, (B) asks that the sequence, twisted by the Möbius function, show no correlation
with any product structure $mn$ whose factor $n$ lies in a range from about $x^{1/3}$ to just below
$\sqrt x$. For $a_k=1[k-2\text{ prime}]$, both
conditions together (with their side conditions) would give infinitely many twin primes. Neither is known: the level is
beyond what even GRH gives, and of (B) the authors write ``we have no idea how to prove \dots{} (B)''. Decomposing $p$
with Heath-Brown's identity \cite{HB82} turns (B) into sums over the quadric $ab-mn=-2$; the part that stays open has no smooth
variable at all (our reading of the decomposition) \here.

Friedlander--Iwaniec's conditions are sufficient for an \emph{asymptotic}; a \emph{lower bound}, which is all that
infinitely many twins needs, asks for less. Harman's sieve \cite{Har} breaks parity for lower bounds with sieve
information only at level $x^{1/2}$, provided Type~II estimates are available in suitable ranges, and Ford and Maynard
\cite{FM24} \pre{} study which combinations of Type~I level and Type~II ranges produce primes, with discontinuities in the
optimal bounds. For the shifted primes $\{p+2\}$, however, no Type~II estimate is known in any range that these
frameworks can use; that, not the level, is the gap.

\subsection{M\"obius-twisted sieve information: how far does it have to reach?}\label{sec:twisted}
There is a third kind of input between plain sieve information and bilinear estimates: sieve information for the
sequence \emph{twisted by the M\"obius function}. It asks whether $\mu(n)a_n$ cancels on the multiples of $d$, for each
modulus $d$ up to some level $D$ (Hooley's condition, as recorded by Ford \cite{Fo05}). This is parity-sensitive
information. For twins, $a_n=1[n-2\text{ prime}]$, the corresponding hypothesis --- $\mu(n)a_n$ equidistributed over
the progressions relative to its total --- is Murty--Vatwani's on $\Lambda(n)\mu(n+2)$, restricted to one residue class
per modulus, which suffices by their remark \cite[p.~647]{MV17} \lit.

In Bombieri's idealised setting (plain sieve information at every level below $x$, bounded weights), a companion paper
\cite{RJB} and a follow-up \cite{Kov26} locate the threshold for $D$ that is uniform in the sequence (Figure~\ref{fig:twisted}):
\begin{itemize}
\item \textbf{Global cancellation alone, $D=1$, does not force primes.} A sequence that equals Selberg's
$1+\lambda(n)$ on integers without small prime factors, with weight $1-\beta\lambda(n)$ on the others,
keeps all sieve data, has $\sum a_n\mu(n)$ as small as for the integers, and vanishes on every large prime. This
answers the case $k=1$ (the prime sum $\sum a_n\Lambda(n)$) of a question Ford left open in 2005 \cite{Fo05}; we found
no earlier answer in the literature citing Ford's paper \here.
\item \textbf{Moduli up to $x^{1/(7\log\log x)}$ are not enough either.} A two-scale version hides the compensation
among integers whose least prime factor is just below $x^{1/\log\log x}$ \here.
\item \textbf{No level below every fixed power is enough.} For every $u(x)\to\infty$ there is a prime-free sequence
with sieve data at every level below $x$ and M\"obius cancellation for all moduli up to $x^{1/u(x)}$; it localises
Selberg's $1+\lambda(n)$ by a Chebyshev polynomial in the number of prime factors from a band just above the M\"obius
level. This answers the question left open in \cite{RJB}; the sequence, and the constants in its sieve data, depend on
$u$ \cite{Kov26} \pre.
\item \textbf{Moduli up to a fixed power $x^{\alpha}$ are enough}, however small $\alpha>0$ is. This is Bombieri's
parametrisation together with the fundamental lemma, following the mechanism of Murty and Vatwani \cite{MV17} \here.
\end{itemize}
Beyond Bombieri's setting the same holds at every fixed level: if $0\le a_n\le C$ has sieve data to level $x^\nu$
with density $g(d)=1/d$ (Ford's normalisation) and M\"obius cancellation of $\mu(n)a_n$ on the multiples of $d\le x^\alpha$
(both with a log-power saving, at every scale), and $\nu+\alpha>1$, then $\sum_{n\le x}a_n\Lambda(n)\sim x$ \here. The proof, written out in the accompanying
repository, is the hyperbola method: restrict to squarefree $n$ (prime powers are negligible), split $\Lambda=\mu*\log$
at a divisor of size $x^\theta$ with $1-\alpha<\theta<\nu$, let the sieve data handle the small divisors, and on
squarefree $n$ write $\mu(n/m)=\mu(m)\mu(n)$ so that the twisted data handle the long M\"obius range. The argument
was suggested by Gemini (Google) in a discussion with the author and checked here. It is the abstract form of a
mechanism known for specific sequences --- Pan for Goldbach (as reported by Huang and Li; we have not read
\cite{Pan82}), Murty and Vatwani for twins \cite{MV17} \lit, Huang and Li for Goldbach under Elliott--Halberstam-type
hypotheses \cite{HL20} \pre{} --- and it settles, for the prime sum and density $1/d$, the case $\alpha+\nu>1$ of Ford's Hooley-type
variant, which he records as open \cite[pp.~3--4]{Fo05}. (The first bullet answers his main question, \cite[p.~3]{Fo05}, in
the other direction: there the twisted information is global only.) It also contains
the fourth bullet above. A 2026 preprint claims a quantitative form near the line $\nu+\alpha=1$ and a partial converse
\cite{Aq26} \pre. The converse --- a prime-free sequence with $\nu+\alpha<1$ at a fixed $\nu$ --- is open
(\S\ref{sec:frontier}). At the borderline $\nu,\alpha\to\frac12$ (ordinary and twisted estimates at every level below $\sqrt x$), Li
\cite{Li26} \pre{} determines the possible prime masses of weights $0\le a_n\le 1+D$, $20/23\le D\le23/20$, when the
twisted tests use only moduli with at most $2\log\log x+s(\log\log x)^{1/3}$ distinct prime factors: a positive share of
primes is forced exactly when $s>s_D$, and $s_D$ increases with $D$, so that for some $s$ the cap $a_n\le2$ forces primes
while a slightly larger cap allows $a_p=0$ at every prime. How large the weights may be matters: for twins the normalised weights $\Lambda(n-2)$ have size $\log x$, and
by \cite{Aq26} \pre{} weights that large leave room for prime-free examples with twisted exponent within about
$(\log x)^{-1+o(1)}$ of $\frac12$ \heur. For twin primes the hyperbola mechanism is Murty and Vatwani's route (\S\ref{sec:crack}): with the primes known
only to level about $\sqrt x$, the twisted level must pass about $\sqrt x$, which is of Type~II strength; whether less
suffices is open. The 2026 methods that claim the global cancellation of $\mu(p+2)$ \pre{} reach progressions only to
moduli of size a power of $\log x$ \heur, and twisted information confined to such moduli cannot force primes even in
Bombieri's setting (second and third bullets above).

The lesson for the map is that a twisted estimate confined to moduli below every fixed power of $x$ can be fooled,
exactly as global cancellation can, while one reaching a fixed power cannot (in Bombieri's setting). A threshold that
depends on fixed rates in the sieve data is not excluded \cite{Kov26}.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\scriptsize,xscale=0.88]
\draw[thick,-{Stealth[length=5pt]}] (0,0) -- (12.4,0) node[right,align=left] {level $D$ of the\\twisted information};
\fill[wall!25] (0,-0.18) rectangle (4.2,0.18);
\fill[wall!12] (4.2,-0.18) rectangle (7.4,0.18);
\fill[ok!30] (7.4,-0.18) rectangle (12,0.18);
\foreach \p/\l in {0/{$1$},4.2/{$x^{1/(7\log\log x)}$},7.4/{$x^{\alpha}$},12/{$x$}}{\draw (\p,-0.25)--(\p,0.25); \node[below=4pt] at (\p,-0.2) {\l};}
\node[align=center,above=6pt] at (2.1,0.2) {no primes forced\\(Theorem A, A$'$ \cite{RJB})};
\node[align=center,above=6pt] at (5.8,0.2) {no primes forced\\(\cite{Kov26}, any $x^{1/u}$)};
\node[align=center,above=6pt] at (9.7,0.2) {primes forced\\(Bombieri; Murty--Vatwani)};
\end{tikzpicture}
\caption{\textbf{How far M\"obius-twisted sieve information reaches}, in Bombieri's setting (plain sieve
information at every level below $x$). A fake sequence with no large primes has all of this
information below $x^{1/(7\log\log x)}$ \cite{RJB}, and below $x^{1/u}$ for any prescribed $u(x)\to\infty$ \cite{Kov26}. From a fixed power $x^{\alpha}$ on, no such fake exists. For the shifted
primes $p+2$ the right-hand side is the route of Murty and Vatwani (Figure~\ref{fig:routes}), which needs the primes equidistributed to level
$x^{1-\alpha}$. The statements are proved in \cite{RJB} \here{} and \cite{Kov26} \pre.}\label{fig:twisted}
\end{figure}

\subsection{Conditional routes to twin primes}\label{sec:routes}

Several hypotheses are known to imply the twin prime conjecture (Figure~\ref{fig:routes}). Each is open, and in each
the parity-breaking content sits in the hypothesis itself.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\scriptsize,
  hyp/.style={draw,rounded corners,fill=soft,align=center,text width=3.6cm,minimum height=0.95cm},
  goal/.style={draw=wall,very thick,rounded corners,fill=wall!8,align=center,text width=3.0cm,minimum height=1.1cm,font=\small\bfseries},
  open/.style={-{Stealth[length=5pt]},thick},
  status/.style={font=\tiny,text=black!60}]
\node[goal] (T) at (0,0) {infinitely many\\twin primes};
\node[hyp] (HL) at (-5.2,2.4) {Hardy--Littlewood for $(p,p+2)$, any positive constant};
\node[hyp] (FI) at (-5.2,0.8) {Friedlander--Iwaniec: level $>x^{2/3}$ \emph{and} bilinear condition (B) for $p+2$ (with side conditions)};
\node[hyp] (MV) at (-5.2,-0.8) {primes equidistributed to level $x^{\theta}$ \emph{and} $\Lambda(n)\mu(n+2)$ to level $x^{1-\theta}$ (Murty--Vatwani)};
\node[hyp] (SZ) at (-5.2,-2.4) {infinitely many Siegel zeros (exceptional characters)};
\node[hyp] (JL) at (5.2,1.6) {joint Selberg--Delange law for $(\Omega(n),\Omega(n+2))$ near the origin};
\node[hyp] (SEL) at (5.2,-1.2) {Selmer parity balanced over a prime-indexed family $E_{t}$, $t=p+1$, $M_E(t)=t^2-1$};
\node[draw,rounded corners,fill=ok!8,align=center,text width=2.6cm,minimum height=0.9cm,font=\scriptsize] (KONE) at (5.2,-3.0) {K1, hence K0 and K0$'$ (\S\ref{sec:crack}); not twins};
\draw[open] (HL) -- (T); \draw[open] (FI) -- (T); \draw[open] (MV) -- (T); \draw[open] (SZ) -- (T);
\draw[open,dashed] (JL) -- (T);
\draw[open,dashed] (SEL) -- (KONE);
\node[status,anchor=north,align=center] at (SZ.south) {excluded by GRH; claimed excluded\\unconditionally (2026, preprints)};
\node[status,anchor=south] at (HL.north) {HL $\Rightarrow$ twins: Lean};
\node[status,anchor=north,align=center,yshift=-3pt] at (JL.south) {our formulation; implies HL if $\partial_z\partial_wF(0,0)>0$};

\end{tikzpicture}
\caption{\textbf{Routes that would work.} Every solid arrow is a theorem (\lit{}, or \Lean{} where marked); every
hypothesis box is open. Dashed arrows are not proved here: in the joint-law route $F$ includes the $\Gamma$ factors, so the twin coefficient
is $\partial_z\partial_wF(0,0)$; passing from a uniform asymptotic to that coefficient is a routine Cauchy-integral
argument (not formalised), and the open point is that $\partial_z\partial_wF(0,0)>0$ is not forced by the hypothesis.
The Selmer box does \emph{not} lead to twins: by Helfgott's formula and Dokchitser--Dokchitser (\S\ref{sec:testedall}),
balanced Selmer parity over that family is, up to locally constant factors not controlled here, a cancellation statement
for $\lambda(p+2)$, which gives at most the K-rungs of \S\ref{sec:crack} (dashed: an outline \here) (over the \emph{whole} family it is binary
Chowla, which the barrier itself assumes). Murty--Vatwani: any fixed $\theta<1$; at $\theta=\tfrac12$ the primes are needed
slightly beyond Bombieri--Vinogradov.}\label{fig:routes}
\end{figure}

\paragraph{Two formulations of the missing input.} Removing what is classical from the routes leaves an open hypothesis
in each. Two of them are formulated in the language of sieves, and they are the natural targets:
\begin{enumerate}
\item \textbf{Bilinear:} Friedlander--Iwaniec's condition (B) for $p+2$ --- the absence of correlation with products
$mn$, $n$ near $\sqrt x$; via Heath-Brown's identity, correlations over the quadric $ab-mn=-2$ with no smooth variable
(\S\ref{sec:typeII}).
\item \textbf{Distributional:} Murty--Vatwani's hypothesis \cite{MV17}: $\Lambda(n)\mu(n+2)$ is equidistributed in
arithmetic progressions relative to its mean, to level $x^{1-\theta}$, together with equidistribution of the primes to level
$x^{\theta}(\log x)^{C}$ \lit.
\end{enumerate}
We do not know whether either implies the other; we believe they are faces of one difficulty \heur. The content of (2)
is the equidistribution \emph{in progressions}; its global part alone is not enough (\S\ref{sec:crack}). Rephrasings of
the twin problem itself --- $\lambda$ along the values of $k^2-1=(k-1)(k+1)$ at the edge, or Selmer parity over a
prime-indexed family of elliptic curves --- are not further formulations of a missing \emph{input}: the first is the
twin problem restated, and the second, read as a cancellation statement, reaches only the K-rungs of
\S\ref{sec:crack}. In the coordinates of \S\ref{sec:plane}: the missing input must supply the part of $G(z,-z)$ that is
even under the double rotation, near $z=0$, with error smaller than $x(\log x)^{-2}$, from information that is neither
sieve information, nor one variable at a time, nor an average over the shift --- and it must reach the single shift $h=2$
\heur.

\subsection{The smallest crack, and where it stops}\label{sec:crack}

Twin primes are the top of a ladder. Its lowest rung that is still a parity statement at the fixed shift $2$ is
\[ \text{K0:}\qquad \lambda(p+2)=-1\ \text{ for infinitely many primes } p, \]
that is, $p+2$ has an \emph{odd} number of prime factors infinitely often; K0$'$ is the same with $+1$. Twin primes imply
K0, since a prime has one prime factor. In the refereed literature both signs are open \cite{Pin10,GGPY08}; at the
shift $-1$ the sign $\mu(p-1)=+1$ infinitely often is claimed in a 2026 AI-generated manuscript \cite{OAIpm1} \pre. (That K0 \emph{or} K0$'$ holds is trivial: there are infinitely many primes, and each
gives one of the two signs \Lean.) What is known goes further in two directions. Chen's theorem gives $\Omega(p+2)\le2$ for
infinitely many $p$: infinitely often $p+2$ is prime, or infinitely often it is a product of two primes, and which is
open \cite{Chen73} \lit\ \LeanH{Chen's theorem}. For the shift, Pintz proved $\lambda(p+d)=-1$ infinitely often for some even $|d|\le16$ (improved to
$|d|\le12$ with Maynard's sieve in \cite{RPM} \here)
\cite{Pin10} \lit. With present inputs that method stops at $12$ \here. Every admissible $5$-tuple has diameter at least
$12$, so a smaller bound needs $4$-tuples; with Maynard's weights on the simplex $M_4\le\frac43\log4<1.85$
\cite[Cor.~6.4]{P8b} \lit{} is below the $2$ the criterion needs at level $\frac12$, and the enlarged supports that push
$M_{4,\varepsilon}$ past $2$ \cite{P8b} take the moduli of the $\lambda$-term beyond level $\frac12$. For any support, a Cauchy--Schwarz bound adapting
\cite[Cor.~6.4]{P8b} gives $M\le s\cdot\frac43\log4$ for weights supported where $\sum t_i\le s$, so a $\lambda$-term made
negligible as a whole needs moduli beyond $x^{3/(4\log4)}\approx x^{0.541}$ for Selberg/Maynard--Tao weights \here{} (\texttt{research/paper-pintz-maynard/scripts/lambda\_level\_bound.py}); the family we tested needs about $x^{0.55}$ in the family we tested (DATA; scripts \texttt{admissible\_search.py},
\texttt{m4eps.py}, \texttt{m4eps\_p2.py} in \texttt{research/paper-pintz-maynard/scripts}) \here. That needs $\lambda$ in
progressions beyond level $\frac12$ for general moduli, in residue classes fixed prime by prime by the tuple
(``CRT-coherent''). The Zhang-type methods that handle such classes go only slightly beyond $\frac12$, and only for
primes with smooth moduli; the spectral methods that pass $\frac12$ need a single fixed residue \heur. A level above
$1/M_4$ for both the primes and $\lambda$ would give the positivity criterion for the tuple $\{0,2,6,8\}$ \heur, and the
criterion gives $|d|\le8$ \Lean. His positivity argument knows how often a tuple member is prime and how often $\lambda=-1$ at an extra
position, but only separately; it concludes that \emph{some} member works. Prescribing the member \emph{within this argument} would need a
sieve level above $1$, beyond even Elliott--Halberstam \here.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\scriptsize,
  box/.style={draw,rounded corners,fill=soft,align=center,text width=3.3cm,minimum height=0.9cm},
  goal/.style={draw=wall,very thick,rounded corners,fill=wall!8,align=center,text width=3.3cm,minimum height=0.9cm},
  claim/.style={draw=amber,thick,dashed,rounded corners,fill=amber!8,align=center,text width=3.3cm,minimum height=0.9cm},
  imp/.style={-{Stealth[length=5pt]},thick,plus}]
\node[box] (K0) at (0,0) {\textbf{K0}: $\lambda(p+2)=-1$\\infinitely often};
\node[box] (K0p) at (4.4,0) {\textbf{K0$'$}: $\lambda(p+2)=+1$\\infinitely often};
\node[box] (K1) at (2.2,2.0) {\textbf{K1}: $\sum_{p\le x}\lambda(p+2)$\\$=o(\pi(x))$};
\node[claim] (MU) at (2.2,4.0) {$\mu(p+2)=\pm1$, each for half of the primes with $p+2$ squarefree (claimed, 2026)};
\node[goal] (TW) at (-4.4,4.0) {\textbf{twin primes}};
\node[box] (DT) at (-4.4,2.0) {twins up to a small dilation:\\$p+2=a\cdot q$, $q$ prime,\\$\Omega(a)=K$ fixed and even};
\draw[imp] (K1) -- (K0); \draw[imp] (K1) -- (K0p);
\draw[imp] (MU) to[bend right=15] (K0); \draw[imp] (MU) to[bend left=25] (K0p);
\draw[imp] (TW) -- node[left,font=\tiny,align=right] {$a=1$} (DT);
\draw[imp] (DT) -- (K0);
\node[draw=ok,thick,rounded corners,fill=ok!8,align=center,text width=6.2cm] (CH) at (2.2,-1.6) {Chen (theorem): $\Omega(p+2)\le2$ infinitely often, so twins \emph{or} infinitely many $p+2=q_1q_2$; which is open. (K0 \emph{or} K0$'$ alone is trivial.)};
\node[font=\small\bfseries,ok] at (2.2,5.1) {cancellation branch (bulk)};
\node[font=\small\bfseries,wall] at (-4.4,5.1) {twins branch (edge)};
\end{tikzpicture}
\caption{\textbf{The ladder of cracks at the shift 2.} Blue arrows are implications proved in Lean, with no hypotheses
\Lean; the green box is Chen's theorem (its disjunction proved in Lean from Chen's statement). In the
dilation box $K$ is fixed (with $K=0$ it is twin primes); the intended case is $a$ small, built from a few primes of a
medium window. The dashed box is a claim in an unrefereed 2026 preprint. The two branches share only the bottom rung.}\label{fig:ladder}
\end{figure}

\paragraph{The 2026 claims.} A wave of unrefereed 2026 work, starting from AI-generated manuscripts released by OpenAI
\cite{OAI007,OAIpm1}, claims the cancellation branch of the ladder \pre.
\begin{itemize}
\item Lü, Wang and Wu \cite{LWW26} state that each sign of $\mu(p+2)$ occurs for half of the primes $p$ with $p+2$
squarefree.
\item Lichtman \cite{Lic26} states ordinary binary Chowla with saving $(\log x)^{1-\varepsilon}$ (his main theorem) and a
rate for $\sum_{p\le x}\mu(p+2)$.
\end{itemize}
Both papers carry AI-assistance statements. Since $\mu(p+2)=-1$ forces $\lambda(p+2)=-1$, either claim would give K0
and K0$'$ (Figure~\ref{fig:ladder}); for Lichtman's rate this also uses that $p+2$ is squarefree for a positive
proportion of $p$ (Mirsky \cite{Mir48}). We treat them as claims. Their mechanism fits the map (\S\ref{sec:cell}): restrict to
$p+2$ with a few prime factors in a medium window, and the forced factor $a$ acts as a \emph{second variable}, which
makes a bilinear (Type~II) estimate possible.

\paragraph{Where it stops.} Twin primes are exactly the case $a=1$, and there the second variable, and with it the gain,
disappears. No choice of window helps: the integers $p+2$ with no prime factor in the window always include the twins
\heur. Murty and Vatwani's theorem \cite{MV17} shows what would cross:
equidistribution of $\Lambda(n)\mu(n+2)$ in progressions to level $x^{1-\theta}$, together with equidistribution of the
primes to level $x^{\theta}(\log x)^{C}$ \lit. At $\theta=\tfrac12$ this asks for the primes slightly beyond Bombieri--Vinogradov and
for $\Lambda(n)\mu(n+2)$ to level $\sqrt x$; more level for the primes lowers the second level. Since the twins contribute a share $1/\log x$ of that sum, such a statement must, we believe, carry sign
information \emph{on} a set of density about $1/\log x$ --- the edge \heur. The smallest crack lives on the cancellation
branch; the twins branch begins exactly where the manufactured variable ends.

\paragraph{Why global cancellation is not enough.} Even the full cancellation branch, granted, does not give twins by
sieve reasoning. Take a model sequence $b_n$ with the local densities of $\Lambda(n-2)$ and put Selberg's weight
$1+\lambda(n)$ on its integers without small prime factors and a small compensation $-\beta\lambda(n)$ on the others
(the construction of \cite{RJB}, transferred to the twin densities, written out in the accompanying repository).
Here $b_n=\sum_{m\mid n}h(m)$ for odd $n$ and $b_n=0$ for even $n$, with $h$ multiplicative on odd squarefree $m$ and
$h(p)=1/(p-2)$; the sums of $b_n\lambda(n)$ over the multiples of $d$ become $\sum_mh(m)$ times sums of $\lambda$ over the
odd multiples of $[d,m]$, which the prime number theorem for $\lambda$ bounds uniformly for $d\le x^{1-\varepsilon}$, with a trivial bound for
large $m$; the compensation $\beta$ is the ratio of densities that cancels the main terms
(\texttt{research/explore/twin-shadow/note.md}). The result has the Type~I data that
Elliott--Halberstam predicts for $p+2$, at every level below $x$; it has $\sum a_n\mu(n)\ll x(\log x)^{-B}$, stronger than
any of the 2026 rates; and it vanishes on every large prime --- in the model, no twins \here. So a cancellation statement for
$\mu(p+2)$ must come with equidistribution in progressions (Murty--Vatwani), or with a non-sieve argument, before it can
reach twins; how far the progressions must reach is the subject of \S\ref{sec:twisted}.

\section{What we tested}\label{sec:testedall}

Each of the following ideas was tested against the two fakes of \S\ref{sec:wall}. None breaks parity at the fixed
shift. We keep them because each failure shows where the wall stands.

\subsection{Elliptic curves and Selmer groups}
Elliptic curves carry a sign, the \emph{root number}, which decides (for the Selmer rank provably, for the rank
conjecturally) whether the number of independent rational solutions is even or odd. Helfgott showed that in a
one-parameter family $E_t$ the root number is $\lambda$ of a polynomial up to locally constant factors,
$W(E_t)=g\cdot h\cdot\lambda(M_E(t))$ \cite{He} \pre (the local factors at the primes of multiplicative reduction combine into
$\mu$ of a squarefree part twisted by quadratic characters; $g$ and $h$ absorb the characters and the square factors); Dokchitser--Dokchitser proved that the parity of the $2^\infty$-Selmer rank
equals the root number \cite{DD10} \lit. So twin-prime parity questions can be rephrased as ``is the Selmer rank of this
curve even or odd''. Two cautions. Balance over the \emph{whole} family is binary Chowla, believed true and assumed by the
twin barrier; only a version over a prime-indexed subfamily would break parity. And the two tools for statistics of
Selmer groups are themselves parity-blind: moments of Selmer sizes cannot see parity (Figure~\ref{fig:selmer}), and
Markov-chain methods for Selmer ranks obtain parity by counting
prime factors mod $2$. Underneath both, in the random-matrix model (and in 2-descent via the Cassels--Tate pairing), Selmer
parity is the size of an alternating matrix mod $2$, and alternating forms have even rank in every characteristic \Lean.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=9cm,height=5cm,ybar,bar width=8pt,xlabel={$s$},ylabel={probability},xtick={0,...,6},ymin=0,area legend,
  legend style={font=\scriptsize,at={(1.03,0.5)},anchor=west}]
\addplot[fill=plus!60,draw=none] table[x=j,y=even]{selmer_table.tex};
\addplot[fill=minus!70,draw=none] table[x=j,y=odd]{selmer_table.tex};
\legend{even parity,odd parity}
\node[font=\scriptsize,align=left,anchor=north east] at (axis cs:6.4,0.8) {$E[2^s]=\selMomA$\\$E[4^s]=\selMomB$\\$E[8^s]=\selMomC$\\(both laws)};
\end{axis}
\end{tikzpicture}
\caption{\textbf{Two laws with the same moments.} In the standard random model of Selmer groups (random alternating
matrices over $\mathbb F_2$, here of size $60$ and $61$), the dimension $s$ of the kernel given even parity (blue) and
given odd parity (orange) have the same moments $E[2^{ms}]$ for every $m$ in the limit of large matrices (Poonen--Rains \cite{PR12} \lit; at
sizes $60$/$61$ they agree to within $10^{-7}$, checked here \num). Methods that compute average sizes of Selmer groups cannot see parity --- the Selmer-group version of
Selberg's fake. The moments grow like $2^{m^2/2}$, too fast for Carleman's condition, so this is an indeterminate moment
problem: the two laws are an explicit instance.}\label{fig:selmer}
\end{figure}

\subsection{The same wall, seen through zeros}\label{sec:zeros}

A zero of a physical partition function on the real axis of its parameter signals a phase transition; Lee and Yang
showed in 1952 \cite{LY52} that for ferromagnets (magnets with an up/down symmetry and aligning interactions) the zeros
are forced onto a circle. Our generating functions are
partition functions of a ``gas'' whose particles are prime factors (the primon gas \cite{Jul90,Spe90}: $z$ is the fugacity, $\Omega(n)$ the
particle number). Where are their zeros? We use the physics only as a guide; no Lee--Yang theorem is involved.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=5.1cm,height=5.1cm,axis equal image,xmin=-2.6,xmax=2.6,ymin=-2.6,ymax=2.6,xlabel={$\operatorname{Re} z$},ylabel={$\operatorname{Im} z$},
  title={\small truth (blue) vs.\ fake (orange)}]
\draw[black!30] (axis cs:0,-2.6) -- (axis cs:0,2.6);
\draw[black!30] (axis cs:-2.6,0) -- (axis cs:2.6,0);
\addplot[only marks,mark=*,mark size=2pt,plus] table[x=re,y=im]{zeros_gen_table.tex};
\addplot[only marks,mark=square*,mark size=1.8pt,minus] table[x=re,y=im]{zeros_fake_table.tex};
\end{axis}
\end{tikzpicture}
\begin{tikzpicture}
\begin{axis}[width=5.1cm,height=5.1cm,axis equal image,xmin=-2.6,xmax=2.6,ymin=-2.6,ymax=2.6,xlabel={$\operatorname{Re} w$},
  title={\small twin slice $P_x(w)/w$}]
\draw[black!30] (axis cs:0,-2.6) -- (axis cs:0,2.6);
\draw[black!30] (axis cs:-2.6,0) -- (axis cs:2.6,0);
\addplot[only marks,mark=triangle*,mark size=2.4pt,ok] table[x=re,y=im]{zeros_slice_table.tex};
\end{axis}
\end{tikzpicture}
\begin{tikzpicture}
\begin{axis}[width=4.6cm,height=5.1cm,xmin=-2.3,xmax=0.4,ymin=-2.2,ymax=2.2,xlabel={$\operatorname{Re} w$},
  title={\small the parity dial $d$},colorbar,colorbar style={width=0.2cm,ylabel={$d$},ylabel style={font=\scriptsize}},
  colormap={dd}{color=(minus) color=(black!20) color=(plus)},point meta min=-1,point meta max=0]
\draw[black!30] (axis cs:0,-2.2) -- (axis cs:0,2.2);
\addplot[scatter,only marks,mark=*,mark size=1.4pt,point meta=\thisrow{d}] table[x=re,y=im]{traj_table.tex};
\end{axis}
\end{tikzpicture}
\caption{\textbf{The zeros} (left and middle panels at $x=10^7$, right panel at $x=10^6$, the largest size at which
the trajectory computation stays light). Left: zeros of $\mathrm{gen}_x$ (blue): one at $-1/\pi(x)$ (invisible at this scale), one
near $-1$ (its distance from $-1$ reflects $\sum\lambda(n)$), the rest at $1.6\lesssim|z|\lesssim2.2$, first in the left half-plane, where the gas ``condenses''
into its cheapest particle, the prime $2$. Inside $|z|<1.95$ all \fakeInner{} zeros of the fake (orange) lie on the imaginary axis at $x=10^7$ \num; the others
sit on the ring near $|z|=2$ with the true zeros. On the axis the fake is a real function, so every sign change is a zero
\Lean. Middle: zeros of the twin slice $P_x(w)=\sum_{p\le x}w^{\Omega(p+2)}$ (divided by $w$) with $|w|<2.6$; none near the
imaginary axis inside $|w|<1.95$ \num. Right: weighting each prime $p$ by $1-d\,\lambda(p+2)$ --- the zeros of
$P_x(w)-d\,P_x(-w)$ --- as $d$ runs from $0$ (the true slice, blue) to $-1$ (the fake, orange), $x=10^6$: a zero on the
negative real axis runs into the origin (at $d=-0.9$ it sits at \edgeZeroMeasured, predicted \edgeZeroPredicted) and a
line of zeros moves onto the imaginary axis \num. Data: \texttt{data/zeros\_*.dat}, \texttt{data/traj.dat}.}\label{fig:zeros}
\end{figure}

Figure~\ref{fig:zeros} answers, and most of what it shows has an elementary origin. The ring of zeros near $|z|=2$
is, we believe, a Jentzsch--Szeg\H{o}-type accumulation \heur at the radius where the Euler factor $(1-z/2)^{-1}$ of the prime $2$ has its
pole; the zero at $-1/\pi(x)$ comes from the constant term (the integer $n=1$); and the real zero that moves into the
origin as the parity dial turns is the first-order root forced by the vanishing constant coefficient. Inside $|z|<1.95$ the fake's zeros lie on the imaginary axis --- the boundary of
Figure~\ref{fig:plane}.
The reason is elementary, much weaker than the Lee--Yang theorem: on that axis the fake equals
$2\operatorname{Re}\mathrm{gen}_x(iy)$, a real function, so every sign change is a zero \Lean. Inside $|z|<1.95$ the true functions have no
zeros within $0.25$ of that line (the nearest is at $\operatorname{Re}z\approx-0.39$) \num; near $|z|=2$ zeros appear
everywhere, including close to the axis. And the quantity at the heart of the problem, $\sum_{p\le x}\lambda(p+2)$, is reflected, to
first order, in the position of the slice's zero near $-1$ \heur.

\begin{takeaway}
\textbf{What the zeros say.} A breakthrough, in this language, could take the form of a theorem keeping zeros away from the imaginary
axis. The obvious ways physics proves such theorems (product structures, cluster expansions, positivity) each reduce, in
the cases we examined, to sieve information or to an Euler product, and proving a zero-free strip directly appears to
cost as much as the original problem \heur. The picture is exact; it is not yet a method.
\end{takeaway}

\subsection{Non-sieve observables}\label{sec:nonsieve}
Some ideas do not reweight divisibility data but bring in a new observable. Table~\ref{tab:nonsieve} lists four, each
with what it can detect and where it stops. The first sees only the sign $\lambda(p+2)$, so it cannot separate $\Omega(p+2)=1$
from $\Omega(p+2)=3,5,\dots$ and reaches at best a rung of the ladder (\S\ref{sec:crack}); for the second no route to
any rung is known; the last two would reach twins only if their obstruction were overcome.

\begin{table}[!htbp]\small
\caption{\textbf{Four non-sieve observables} (from an outside discussion with Google Gemini; assessed here). ``Furthest rung'' assumes
the obstruction were overcome.}\label{tab:nonsieve}
\begin{tabular}{>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{2.0cm}}\toprule
observable & what it detects & obstruction & furthest rung\\\midrule
central values $L(E_{p+1},\tfrac12)$, $M_E(t)=t^2-1$ & vanish when the root number is $-1$, i.e.\ a sign of $\lambda(p+2)$ up to local factors (Helfgott \pre; Dokchitser--Dokchitser \lit) & conductor $\gg p^2$ for a family of about $x/\log x$ members; no smooth variable \heur & K1 (hence K0 and K0$'$)\\
$p$-derivations, $\Lambda$-rings & exact product rule \Lean & not additive, so the shift $+2$ is not invisible ($p=2$ \Lean); each $\delta_p$ sees one prime \heur & none known\\
higher-rank spectral methods into Harman / Ford--Maynard & bilinear sums with smooth or well-factorable variables \lit & the critical piece of (B) has no smooth variable (\S\ref{sec:typeII}) & twins (via Type~II)\\
M\"obius-twisted level dial & primes once the ordinary and twisted levels exceed $1$ \here & the known route needs twisted level beyond about $\sqrt x$ unconditionally & twins (with Type~II strength)\\
\bottomrule\end{tabular}
\end{table}

\paragraph{Neutrality against external fields is known; the barrier is the sequence's own shift} \heur. The Liouville
function does not pretend to be any \emph{fixed} $\chi(n)n^{it}$; this is unconditional, from the prime number theorem
for Dirichlet $L$-functions \lit. What GRH (or the claimed exclusion of Siegel zeros) rules out is different: a
\emph{moving} sequence of real characters $\chi_q$, $q=q(x)\to\infty$, with $\chi_q(p)=-1$ for almost all $p\le x$ ---
the scenario in which Heath-Brown's twin-prime theorem applies \lit. It is orthogonal to
$e(\alpha n)$ (Davenport \cite{Dav37}) and to nilsequences (Green--Tao \cite{GT12}) \lit, and in general (Sarnak's conjecture) believed orthogonal to
every low-complexity sequence. None of this is what twin primes need. They need $\lambda$ tested against its \emph{own}
shift on the primes, $\Lambda(n)\lambda(n+2)$: a self-coupling on a sparse set, which (with $\mu$ in place of $\lambda$) is Murty--Vatwani's
hypothesis in its progression-uniform form.

\subsection{Other ideas, and what the failures have in common}\label{sec:tried}

The map was drawn by trying things. Table~\ref{tab:tried} lists them, each with the wall it hit. The failures are the map:
each one marks a place where the wall is.

\begin{table}[!htbp]
\small
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{4.2cm}>{\raggedright\arraybackslash}p{2.1cm}X}
\toprule
idea & verdict & why, in plain words \\
\midrule
keep all of $\Omega$, not just its parity & dead \Lean\ \here & the complex phases $e^{i\theta\Omega}$ contain exactly the table of Fig.~\ref{fig:checker}; no new information \\
continue analytically from where the sieve sees & dead \here & truth and fake agree there and differ only in the coefficient we want \\
add finitely many extra sign facts & dead \lit & below full level the set of sequences a sieve can't tell from the primes is infinite-dimensional (Ford 2005; Ford--Maynard, preprint) \\
shrink the averaging window under GRH & dead \lit & these arguments fail below about $\log x$; about $\sqrt H$ exceptional shifts remain \\
dilations, tilted entropy decrement & dead \here & each dilation costs a factor $|zw|$ at the twin corner \\
a ``hidden layer'': number rings & dead for pairs \here & sizes (norms) multiply, so a prime pair is always two prime objects \\
a symmetry flipping $\lambda$ that commutes with $+2$ & impossible \here & it would force $\lambda(n+c)=-\lambda(n)$ for all $n$ and some fixed shift $c$ \\
$\lambda$ locally like a character & refuted \num & $\lambda$ looked like the character mod $163$ on smooth numbers below $2000$, a coincidence of the field $\mathbb Q(\sqrt{-163})$; it fades \\
L-functions indexed by the shift & no object \heur & no family of L-functions whose members are indexed by $h$ is known \\
Selmer statistics & dead \lit & moments are parity-blind; Markov chains count primes mod $2$ \\
Lee--Yang zeros & reformulation \here & the only product structure available is the sieve's own \\
a trinity instead of a parity & answered \Lean\ \here & only $-1$ lands on a pole of $\Gamma$ \\
physical analogies (topological indices, supersymmetry, diffraction) & no method \heur & each reduces to an Euler product, a continuous family (function fields only), or positivity \\
digit polynomials & closed at tested scale & the derivative exists, but in our tests carries left no multiplicative information \num \\
Fermat's test at the shift, $(p+2)\mid2^{p+1}-1$ & no estimate \heur & the fake fails it, but no method handles $2^{p+1}$ mod $p+2$ without factoring \\
Chen's switching & gains level \heur & not parity: the remaining gap is the bilinear condition again \\
spectral expansion over GL(2) & no saving \heur & even GRH for every $L$-function loses the size of the family; a smooth variable is needed \\
\bottomrule
\end{tabularx}
\caption{Ideas tested, with the wall each one met, and the status of each verdict. Details are in the accompanying
repository.}\label{tab:tried}
\end{table}

\paragraph{What the failures have in common} \heur. Every statistic we tried was of one of three kinds.
\begin{itemize}
\item \emph{Linear functionals indexed by moduli} --- sums over progressions, moments, sieve counts. A fake built against
these (Selberg's, or the ones of \S\ref{sec:crack}) shares all of them.
\item \emph{Bounds over arbitrary coefficients} --- bilinear (Type~II) estimates, $\sum_{m,n}\alpha_m\beta_na_{mn}$ for all
$\alpha,\beta$. These do distinguish a fake from the truth, and they break parity where they are available
(\S\ref{sec:typeII}); none was available to us at the fixed shift.
\item \emph{Exact tests for each integer} --- Fermat's or Wilson's test, or the divisor threshold
$\sigma(m)-m-1<\sqrt m$ that characterises primes among $m\ge2$. The fake fails them, but they cannot be summed or estimated without
factoring.
\end{itemize}
The tests we built and could evaluate were all of the first kind.

\section{The open frontier}\label{sec:frontier}

We end with the questions that the map leaves open, sorted by how close to the wall they are. Each states what is
missing, not a claim.
\begin{enumerate}
\item \textbf{The missing input.} Prove a bilinear (Type~II) estimate for $p+2$ in the range near $\sqrt x$
(Friedlander--Iwaniec's (B)), or the equidistribution of $\Lambda(n)\mu(n+2)$ in progressions to some fixed level
$x^{\alpha}$ (Murty--Vatwani's hypothesis, which also needs the primes to level $x^{1-\alpha}$) (\S\ref{sec:suffice}).
\item \textbf{The ladder.} Prove K0, or prove K0$'$ (\S\ref{sec:crack}), in the refereed literature, and check the
2026 claims that would give both.
\item \textbf{Global versus local cancellation.} A cancellation statement for $\mu(p+2)$ alone cannot reach twins by
sieve reasoning (\S\ref{sec:crack}); the same is expected for $\lambda(p+2)$ (an outline exists, not yet checked). Is there a non-sieve
argument that converts it into twins, or a proof that none exists in a precise model?
\item \textbf{The twisted level.} In Bombieri's setting a fixed level $x^\alpha$ suffices and no level $x^{1/u}$,
$u\to\infty$, does uniformly in the sequence \cite{RJB,Kov26}. Is there a threshold below fixed powers that depends only
on fixed rates in the sieve data (\S\ref{sec:twisted})?
\item \textbf{A derivative over $\mathbb Z$.} Over $\mathbb F_q[T]$ the parity-breaking step is a shift-invariant
derivative (\S\ref{sec:ff}). Over $\mathbb Z$ no nonzero additive map obeys the Leibniz rule. The literal shape Sawin and Shusterman would need --- a map from
$\mathbb Z$ to $\mathbb F_q[T]$ sending odd primes to irreducibles with $(\varphi(n+2))'=(\varphi(n))'$ for odd $n$ and with
$\varphi(1)$ constant (as for any multiplicative map, $\varphi(1)=1$) --- does not exist:
the derivative would be constant along $1,3,5,\dots$, hence $0$, and over a finite field an irreducible polynomial has
nonzero derivative (\texttt{no\_pellet\_encoding}) \Lean. Without the condition on $\varphi(1)$ the statement fails:
$\varphi(n)=T+(n\bmod p)$ sends everything to irreducibles of derivative $1$. Is there a substitute of another kind (not a polynomial encoding; e.g.\ from $\Lambda$-rings)
that gives a fixed-shift identity for $\mu$?
\item \textbf{The complementary-level converse.} For fixed $\nu<1$ and $\alpha<1-\nu$, is there a sequence
$0\le a_n\le2$ with sieve data to level $x^\nu$, M\"obius cancellation in progressions up to $x^\alpha$ (including the
global sum), and no primes? (The case $\nu+\alpha>1$ forces primes, \S\ref{sec:twisted}.) And does the hyperbola
argument extend from primes ($k=1$) to Bombieri's $\Lambda_k$, $k\ge2$?
\item \textbf{The shortest twisted range for twins.} For each fixed $\varepsilon\in(0,\frac12]$, the primes $\equiv-2$
to level $x^{1-\varepsilon}$ (an Elliott--Halberstam statement for one residue class) together with
\[\textstyle\sum_{m\le x^{\varepsilon}}\mu(m)\log m\sum_{mx^{1-\varepsilon}<n\le x,\,m\mid n}\mu(n)\Lambda(n-2)=o(x)\]
give the twin asymptotic: the hyperbola
identity of \S\ref{sec:twisted} with Murty--Vatwani's mechanism \here{} (the non-squarefree terms and the comparison with Murty and Vatwani's quantitative
hypotheses remain to be checked). By \cite{Kov26} nothing below a fixed power can work uniformly in the sequence in the
abstract setting. A natural attack --- Cauchy--Schwarz over the cofactor $k=n/m$ and pair
correlations $\sum_k\Lambda(m_1k-2)\Lambda(m_2k-2)$ --- does not help: with the true coefficients the squared sum is the
twisted statement for moduli near $x^{1-\varepsilon}$ in mean square, no weaker for $\varepsilon<\frac12$ and the same at
$\varepsilon=\frac12$ \here; an attack through this decomposition must use the oscillation of $\mu$ on the cofactor \heur. Can the 2026 methods \cite{LWW26,Lic26} \pre{} be made uniform even for moduli up to a power of $\log x$?
\end{enumerate}
Any new idea should first pass the checklist below.

\subsection{A checklist for a new idea}\label{sec:checklist}

\begin{enumerate}
\item Translate Selberg's example and the gap-2 fake into the idea's language. If they survive, the idea does not touch
the wall.
\item Which row of Figure~\ref{fig:matrix} does it use? Which missing column does it supply, and how?
\item Where does it act in the $z$-plane --- the slope at $0$, the left half-plane, the imaginary axis?
\item Edge or bulk? Twin primes are in every bulk method's exceptional set.
\item If it averages over shifts: how does it get to one shift, past the floor, the collapse and the invisibility?
\item Which cell of Figure~\ref{fig:cell} does it occupy? If it needs a second variable, where does that come from?
\item If it uses an analogy, apply it to the exact object, the pair $(n,n+2)$.
\end{enumerate}

\section{Disclosure of AI use}\label{sec:how}

This paper was prepared with extensive use of AI systems (chiefly Anthropic Claude) for derivations, code, numerics,
formal proofs and drafting, under the author's direction. Outside reviews came from Google Gemini and OpenAI systems;
the hyperbola argument of \S\ref{sec:twisted} was suggested by Gemini. Every number comes from a script, every formal statement is a Lean
theorem on the standard axioms (names in Appendix~\ref{app:lean}), and the code, data and Lean sources are in the
accompanying repository. We did not need
RH or GRH anywhere; where they appear, the statement is the classical conditional one. The paper proves nothing about twin
primes; its aim is to locate each wall precisely and to record what was tried.

\paragraph{Changes in Version 3.} \S\ref{sec:twisted} records the follow-up \cite{Kov26}, which settles the
threshold question of \cite{RJB}, and Li's borderline theorem \cite{Li26}; the abstract and Figure~\ref{fig:twisted} are updated accordingly, and frontier item~4 is restated;
\S\ref{sec:crack} gives a lower bound for the level the $|d|\le8$ route would need when the $\lambda$-term is made
negligible as a whole, for every support of the weights; the frontier replaces the joint law at the origin (a
reformulation: a law uniform enough near $(0,0)$ already contains the twin count) by the shortest twisted range for twins,
and records why one natural attack on it does not help. Hexagon numbers are added to \cite{RPM,RJB}, and the note on how
references were checked is made precise.

\paragraph{Changes in Version 2.} \S\ref{sec:ff} gives Sawin and Shusterman's levels with theorem numbers and adds
two no-gos (transport of the factorisation; a polynomial encoding over $\mathbb Z$, frontier item~5); \S\ref{sec:twisted}
attributes the hyperbola mechanism (Pan, Murty--Vatwani, Huang--Li) and separates Ford's two questions;
\S\ref{sec:crack} adds the improvement of Pintz's shift to $|d|\le12$ \cite{RPM} and where that method stops; Table~1,
the glossary and Appendix~\ref{app:lean} are corrected and extended. Version~1 is archived with the repository.

\appendix
\section{Glossary}\label{app:gloss}
{\small
\begin{description}
\item[$\Omega(n)$, $\lambda(n)$, $\mu(n)$, $\Lambda(n)$.] Number of prime factors with multiplicity; $(-1)^{\Omega(n)}$; the
Möbius function ($\lambda$ on squarefree $n$, $0$ otherwise); $\log p$ if $n$ is a power of $p$, else $0$.
\item[Sieve information, level.] The counts of multiples $A_d$ for $d\le D$, with small average error; $D=x^\theta$ is the
level (Fig.~\ref{fig:ruler}). Also called Type~I information.
\item[Type II (bilinear) information.] Estimates for sums $\sum\alpha_m\beta_n a_{mn}$ with arbitrary coefficients; the kind
of information that can break parity (\S\ref{sec:typeII}, row 7 of Fig.~\ref{fig:matrix}).
\item[Bombieri's setting, twisted level.] Bombieri's asymptotic sieve: sieve information at every level below $x$, with
bounded weights. The twisted level is the range of moduli $d$ for which $\mu(n)a_n$ is known to cancel on the multiples of
$d$ (\S\ref{sec:twisted}).
\item[Murty--Vatwani hypothesis.] Equidistribution of $\Lambda(n)\mu(n+2)$ in progressions to level $x^{1-\theta}$,
together with the primes to level $x^{\theta}(\log x)^C$; together they give twin primes \cite{MV17}.
\item[K0, K0$'$, K1.] $\lambda(p+2)=-1$ for infinitely many primes $p$; the same with $+1$; $\sum_{p\le x}\lambda(p+2)=o(\pi(x))$.
K1 implies both, twin primes imply K0 (\S\ref{sec:crack}).
\item[Bombieri--Vinogradov, Elliott--Halberstam (EH).] Primes are well distributed in progressions to level $x^{1/2}$
(theorem), to almost $x$ (conjecture).
\item[Selberg--Delange.] The prime number theorem for $\sum z^{\Omega(n)}$: from its Dirichlet series $\zeta(s)^z\times$
(harmless) one gets $x(\log x)^{z-1}H(z)/\Gamma(z)$.
\item[$\Gamma$, $1/\Gamma$.] Euler's Gamma function; all we use is that $1/\Gamma(z)$ vanishes exactly at $0,-1,-2,\dots$
\item[Singular series.] The product of local correction factors in the Hardy--Littlewood prediction; it explains the jumps
in Fig.~\ref{fig:bars}.
\item[Chowla's conjecture.] $\lambda(n)\lambda(n+h)$ averages to $0$; believed; log-averaged two-point form proved by Tao
\cite{Tao16}; ordinary two-point form claimed in 2026 \cite{OAI007,Lic26} \pre. Its version in progressions (needed by
the barrier for twins) is open.
\item[RH, GRH, Siegel zero.] The Riemann hypothesis; its generalisation to Dirichlet $L$-functions; a hypothetical real zero
very close to $1$ that GRH excludes (an infinite sequence of such zeros --- real primitive characters $\chi\bmod q$ with
a real zero $\beta$ of $L(s,\chi)$ and $(1-\beta)\log q\to0$ --- would imply twin primes, Heath-Brown \cite{HB83}).
Modern refinements of the Siegel-zero route are \cite{TT22,MM23} \lit. Unconditional exclusion of such zeros is claimed in a 2026 AI-generated manuscript \cite{OAILS}, with detailed independent
accounts \cite{Ban26,Ker26} \pre; if it stands, this route to twin primes is empty.
\item[Gowers norms, $U^2$.] Measures of how a function correlates with itself over all shifts; the engine behind results on
patterns in primes.
\item[Entropy decrement, bulk, exceptional set.] Tao's method for sign patterns of $\lambda$; it needs a prime factor in
prescribed ranges (the bulk), and the integers without one form the exceptional set (Fig.~\ref{fig:edge}).
\item[Pellet's formula, derivation.] Over $\mathbb F_q[T]$, $\mu(f)$ is a character of the discriminant of $f$; a
derivation is a map obeying the product rule, like $d/dT$.
\item[Root number, Selmer group.] The sign in the functional equation of an elliptic curve's $L$-function; a computable group
whose rank bounds the number of independent rational points; for the $2^\infty$-Selmer rank, its parity equals the root
number (Dokchitser--Dokchitser).
\item[Lee--Yang zeros, fugacity.] Complex zeros of a partition function; the fugacity is the weight per particle, here $z$.
\end{description}}

\section{Formal statements (Lean 4 / Mathlib)}\label{app:lean}
Project \texttt{research/lean/Parity}. Each theorem builds without \texttt{sorry} on \texttt{propext},
\texttt{Classical.choice}, \texttt{Quot.sound}; hypotheses are named \texttt{hyp\_*} and passed as arguments. The comparison of each Lean statement with its informal
reading is recorded, theorem by theorem, in \texttt{research/lean/STATUS.md}; for several entries, including the derivation no-gos and the Pintz--Maynard deductions, it is still pending.
{\small\sloppy
\begin{itemize}
\item \texttt{twinPrimeConjecture\_iff\_countUnbounded}: the conjecture iff the twin count is unbounded.
\texttt{twinPrimeConjecture\_of\_twinAsymp} (\texttt{hyp\_twinAsymp}): Hardy--Littlewood with any positive constant implies it.
\item \texttt{jointCount\_one\_one}: the $(1,1)$ cell is the twin count. \texttt{selbergGen\_eq}, \texttt{selbergGen\_even},
\texttt{gap2Gen\_eq}, \texttt{gap2Gen\_odd'}: the fakes as rotations
(\texttt{jointCount\_one\_one} counts the cell exactly; that it is the coefficient of $z^1w^1$ holds by definition). \texttt{boundary\_coeff\_two}: $T(2,0)-T(1,1)+T(0,2)=-\#$twins, which is $[z^2]G(z,-z)$.
\item \texttt{norm\_gen\_neg\_of\_re\_eq\_zero}: Fact~\ref{fact:P1}(a). \texttt{gen\_coeff\_one}, \texttt{selberg\_coeff\_one}:
Fact~\ref{fact:P1}(c) (the prime count is the $z^1$ coefficient; the fake's is $0$). \texttt{selberg\_ambiguity\_negligible\_compact},
\texttt{selberg\_ambiguity\_dominant\_compact} (\texttt{hyp\_selbergDelange}): Fact~\ref{fact:P1}(b).
\item \emph{Hypotheses used below.} Classical theorems taken as hypotheses (not formalised): \texttt{hyp\_selbergDelange},
\texttt{hyp\_liouville\_typeI} (the prime number theorem for $\lambda$ in sieve form), \texttt{hyp\_chebyshev}. Open
conjectures: \texttt{hyp\_chowla\_typeI'} (binary Chowla in progressions), \texttt{hyp\_twinsDense}, \texttt{hyp\_twinAsymp}.
The barrier theorems carry the side condition $\theta\ge\frac12$ (sieve level at least $\sqrt x$). It is not used in the
proofs; it is a semantic guard. Below it there are $x^\theta$-rough composites up to $x$, and weights built from them
satisfy the conclusions without any $\lambda$ information (for $\theta\le0$ this is proved in Lean); for $\theta\ge\frac12$
every composite up to $x$ has a prime factor at most $x^\theta$, so the only remaining obstruction is parity. The twin version reads
\begin{quote}\small\ttfamily theorem parity\_barrier\_twins\_dense (h$\theta$ : 1/2 $\le$ $\theta$) (h : hyp\_chowla\_typeI' $\theta$)\\
\ \ (hT : hyp\_twinsDense) : $\neg$ $\exists$ P, ($\forall$ a b, PairTypeIEquiv' $\theta$ a b $\to$ (P a $\leftrightarrow$ P b)) $\wedge$\\
\ \ $\forall$ a, ($\forall$ n, 0 $\le$ a n $\wedge$ a n $\le$ 2) $\to$ (P a $\leftrightarrow$ DetectsTwinsDensely a)\end{quote}
\item \texttt{parity\_barrier\_primes\_dense}: the prime version (no procedure invariant under sieve data decides, for
weights $0\le a\le2$, whether $a$ puts mass $\gg x/\log x$ on primes); \texttt{twin\_detector\_refutes\_dense}: the twin
version with conclusion $\neg$\,\texttt{hyp\_twinsDense}.
\item \texttt{selbergGen\_imAxis}, \texttt{selbergGen\_zero\_of\_sign\_change}: the fake is real on the imaginary axis; a
sign change gives a zero there.
\item \texttt{inv\_Gamma\_eq\_zero\_of\_norm\_one}, \texttt{inv\_Gamma\_root\_of\_unity}: on the unit circle, $1/\Gamma$
vanishes only at $-1$.
\item \texttt{alt\_finrank\_ker\_mod\_two}: an alternating form's kernel has the parity of the dimension.
\item \texttt{sum\_liouville\_multiples}: $\sum_{n\le x,\,d\mid n}\lambda(n)=\lambda(d)\sum_{m\le x/d}\lambda(m)$ (the box in \S\ref{sec:wall}).
\item \texttt{twin\_imp\_K0}, \texttt{muSign\_neg\_imp\_K0}, \texttt{muSign\_pos\_imp\_K0'}, \texttt{K1\_imp\_K0\_and\_K0'},
\texttt{dilatedTwins\_even\_imp\_K0}: the implications of Figure~\ref{fig:ladder}, without hypotheses;
\texttt{K0\_or\_K0'}: K0 or K0$'$, with no hypothesis (it is trivial); \texttt{chen\_imp\_prime\_or\_semiprime}
(\texttt{hyp\_chen}, Chen's theorem): $\Omega(p+2)=1$ infinitely often or $\Omega(p+2)=2$ infinitely often.
\item \texttt{digitPoly\_eval}, \texttt{digitPoly\_add\_two}, \texttt{derivative\_digitPoly\_add\_two},
\texttt{digitPoly\_mul\_sub\_dvd}: digit polynomials, the no-carry shift, and the carry identity.
\item \texttt{leibniz\_additive\_eq\_zero}: an additive map $\mathbb Z\to\mathbb Z$ obeying the Leibniz rule is $0$.
\texttt{buium\_product}, \texttt{buium\_add}, \texttt{buium\_two\_shift}: Buium's product rule, its additivity defect
(minus the carry polynomial), and $\delta_2(n+2)-\delta_2(n)=-2n-1$. \texttt{no\_shift\_multiplicative}: the transport
no-go of \S\ref{sec:ff} (its conclusion is $\varphi\equiv0$, $c=0$ or $c=2$; the step to $0$, $1$ or $n\mapsto n$ is one line
more, not formalised). \texttt{no\_pellet\_encoding}: frontier item on a derivative over $\mathbb Z$ (with
$\varphi(1)'=0$; over a perfect field an irreducible polynomial has nonzero derivative).
\item \texttt{theoremA8\_of\_hyp} (\texttt{hyp\_pintzMaynard} for the $4$-tuple $\{0,2,6,8\}$ with $r=4$): the conditional
$|d|\le8$ of \S\ref{sec:crack}; the unconditional $|d|\le12$ and its Lean reduction are in \cite{RPM}.
\end{itemize}}

\section{References}\label{app:bib}
Bibliographic data of the references of Version~1 were checked against Crossref, zbMATH Open and arXiv records;
later additions are given as found on the cited arXiv, Hexagon, Zenodo or publisher pages. The catalogue of 43 parity-breaking
results behind Figure~\ref{fig:cell} is in the accompanying repository.

\end{document}